\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{enumitem,xcolor,fancyhdr,etoolbox,tikz}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Spatial profiles of multiplicative orbits},pdfsubject={Equidistribution, empirical limits and sharp dimension spectra}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\dpak}{\dim_{\mathrm P}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Ind}{\mathbf 1}
\newcommand{\cD}{\mathcal D}

\newcommand{\RR}{\mathsf R}
\newcommand{\WW}{\mathsf W}

\newcommand{\sg}{\operatorname{sing}}
\newcommand{\haar}{\mathfrak m}
\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\ang}{\mathsf A}
\newcommand{\cov}{\mathcal C}
\newcommand{\mx}{\mathsf M}

\hypersetup{bookmarksdepth=2}
\newcommand{\HH}{\mathcal H}

\newcommand{\di}{\dim_{\mathrm H}}

\newcommand{\pa}{\mathcal P}

\newcommand{\ubar}{\underline{\kappa}}
\newcommand{\obar}{\overline{\kappa}}

\newcommand{\vol}{\operatorname{vol}}

\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Spatial profiles of multiplicative orbits}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Spatial profiles of multiplicative orbits\par}
\medskip
{\large Equidistribution, empirical limits and sharp dimension spectra\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
We study weak limits of the points $b_1^{u_1}\cdots b_d^{u_d}x$
modulo one, keeping track of where in the averaging window the points
occur. For integer generators of multiplicative rank at least two,
we give a formula for the Hausdorff dimension of the starting points
admitting a prescribed attainable joint limit. It depends only on the
region where the conditional law differs from Haar measure. We also
determine the possible pairs of lower and upper information rates.

A consequence is simultaneous equidistribution in every fixed window
of positive volume and null boundary, almost everywhere for any
measure of positive exact dimension. For coprime generators we compute
the sharp tradeoff between Hausdorff dimension, packing dimension and
the singular mass of a limit in a rectangular window. In rank two this
reduces to a finite piecewise quadratic calculation. In particular we
give the exact Hausdorff spectrum for squares of exponents of $2$ and $3$.

The proof converts a positive density of short descriptions into
a covering by simplices on which the loss of information is complete.
In the reverse direction we interpolate arbitrary orbit samples on
finite families with strict slack, with Haar measure elsewhere,
then pass to general profiles by approximation. We use positive
entropy rigidity and the subspace theorem. We assume no
classification of zero entropy measures.
\end{abstract}
{\small\renewcommand{\baselinestretch}{0.93}\selectfont\tableofcontents\par}
\clearpage

\section{Two examples and the main consequences}\label{sec:first}

Let $\T=\R/\Z$ and let $\haar$ be its Haar probability. Consider
\[
        \mu_N^x=\frac1{N^2}\sum_{0\le i,j<N}\delta_{2^i3^j x}.
\]
Every weak limit is invariant under doubling and tripling. Its
absolutely continuous part is a multiple of $\haar$, as one sees by
taking Fourier coefficients. Write $\sg(\mu)$ for the mass of its
singular part. How large can this mass be on a set of prescribed
dimension? The answer changes if we replace the square by the
first $N^2$ terms of the sequence $1,2,3,4,6,8,9,12,\ldots$.

\subsection{The square of exponents}

Let $A(x)$ be the supremum of $\sg(\mu)$ over the weak accumulation
points of $\mu_N^x$. We take a supremum since singular mass may drop
under weak convergence. One can instead fix a finite orbit $O$ on
which both maps act by permutations and together act transitively,
and use the supremum $A_O(x)$ of $\mu(O)$. An example is $O=\{0\}$.

\begin{theorem}\label{th:square}
Set $p=\log 2/\log 6$ and put
\[
 m(a)=a-\frac{\sqrt{1+4a(1-a)}-1}{2},\qquad
 F_p(a)=
 \begin{cases}
  \dfrac{m(a)}{4p(1-p)} & m(a)\le 2pa,\\[5pt]
  \dfrac{pa-p^2a^2/m(a)}{p(1-p)} & m(a)>2pa .
 \end{cases}
\]
For $0<p\le1/2$ the function $F_p$ increases continuously and strictly from zero to
one on $[0,1]$. For $0<v<1$ and $B=A$ or $A_O$,
\[
  \di\{x:B(x)\ge v\}=\di\{x:B(x)=v\}=1-F_p^{-1}(v).
\]
Both sets have infinite Hausdorff measure at this dimension in
every open interval and have packing dimension one. One may take
the intersection of the exact levels for $A$ and all the $A_O$.
The assertions hold along any prescribed subsequence tending to infinity.
\end{theorem}

The two formulas come from a change in the optimal location of a
triangle when one of its sides reaches the short edge of the rectangle.
For example, if the ranges of the two exponents are chosen to make
$i\log 2$ and $j\log 3$ have the same maximum height up to $O(1)$,
then $p=1/2$. The dimension in the theorem is then
\[
                         1-\frac{v+\sqrt{v(2-v)}}2 .
\]
For the first products in increasing order, the domain is triangular
and the corresponding answer is $1-\sqrt v$.

\subsection{A consequence for arbitrary measures}

For integers $b_i\ge2$, write $b^u=\prod_{i=1}^d b_i^{u_i}$.
We assume that two of the $b_i$ are multiplicatively independent.
A window is a bounded Jordan measurable subset of $\R_{\ge0}^d$
of positive volume. Use the notation $N W=\{Nz:z\in W\}$.

\begin{theorem}\label{th:exact}
Let $\sigma$ be a Borel probability on $\T$. At $\sigma$-almost every
point $x$ where the limit
\[
             \lim_{\rho\downarrow0}
                 \frac{\log\sigma(B(x,\rho))}{\log\rho}
\]
exists and is positive, the following holds simultaneously for every
such list of integers and every window $W$. As $N\to\infty$ through
real values, for each continuous $f$ on $\overline W\times\T$,
\begin{equation}\label{eq:generic}
 \frac1{N^d}\sum_{u\in NW\cap\Z^d}
       f(u/N,b^u x)
   \longrightarrow \int_W\int_\T f(z,y)\dd\haar(y)\dd z .
\end{equation}
\end{theorem}

In particular this holds almost everywhere for every positive
exact-dimensional probability, with no invariance condition on
that probability. The lists can include $6,10$ or $2,3,6$.
The assertion concerns full-dimensional windows in parameter space.
It gives no assertion of normality to either single base.
For instance the middle-thirds Cantor probability satisfies the
hypothesis, and its typical point is not normal to base three.

\subsection{A sharp inequality for two dimensions}

For this subsection take $b_1,\ldots,b_d$ pairwise coprime, $d\ge2$,
and use the exponent ranges $0\le u_i<L_i N$ with $L_i>0$.
Use probability normalization, and again write $A,A_O$ for the
statistics just defined. Work in height coordinates with sides
\[
        p_i=\frac{L_i\log b_i}{\sum_j L_j\log b_j},\qquad
        P=\prod_i p_i .
\]
For $h,z\ge0$, $h+z\le1$, let $l_i=\min(p_i,L)$ where
$\sum_i l_i=h+z$. The lengths are unique. Define
\[
 V_p(h,z)=P^{-1}\vol\{0\le x_i\le l_i,\ \textstyle\sum x_i\le h\}.
\]
Given $0\le s\le r\le1$, put $a=1-s$ and $b=1-s/r$ when $r>0$,
taking $a=b=1$ if $s=r=0$. The scalar $b$ in this formula will
only be used where it is distinguishable from the list of bases.
Define
\begin{equation}\label{eq:box}
 \mx_p(s,r)=
 \sup_{0=t_0<\cdots<t_k=1}
       \sum_{i=1}^k V_p\big(\min\{a(t_i-t_{i-1}),bt_i\},1-t_i\big).
\end{equation}

\begin{theorem}\label{th:trade}
For every nonempty $E\subset\T$,
\[
         \inf_{x\in E} A(x)
         \ \le\ \mx_p(\di E,\dpak E).
\]
For each pair $s,r$ there is a common set of Hausdorff dimension $s$
and packing dimension $r$ on which $A$ and every $A_O$ equal
$\mx_p(s,r)$. The limiting laws attaining the indicated masses
can be required to exist as subsequential limits. For $s<1$ the set
has infinite $\HH^s$ measure locally. One can impose these equalities
for countably many rectangular systems, each with its own sequence
of sampling scales and its own value of \eqref{eq:box}.
\end{theorem}

In particular a fixed positive departure in singular mass forces a
gap between the two dimensions if the Hausdorff dimension is positive.
For fixed $0<s<1$ the sharp size of the departure allowed as $r\downarrow s$
is
\[
            \mx_p(s,r)\ \sim\
           \frac{(1-s)(1-s/r)^{d-1}}{d\,d!\prod_i p_i}.
\]
In dimension two we evaluate \eqref{eq:box} by maximizing a strictly
concave piecewise quadratic function of one variable
(Section~\ref{sec:two}). For the square of exponents of $2,3$,
$\mx_p(1/2,3/4)=0.1786548\ldots$.

\subsection{Relation to previous results}

The question about doubling and tripling goes back to Furstenberg.
The positive entropy theorems of Rudolph and Johnson
\cite{Rudolph,Johnson} are central to our approach. The existence
of a nonatomic singular ergodic law at zero entropy is left open
throughout.

For the sequence in increasing multiplier order, Fan, Queff\'elec
and Queff\'elec \cite[Theorems~2.7 and 2.9]{FQQ} proved positive
dimension of the exceptional set and constructed a Rajchman
measure on it. Their survey \cite[Theorem~3.5]{FQQs} records
full dimension. For the square of exponents Usuki
\cite[Theorem~1.4 and Corollary~1.5]{Usuki} proved full dimension
for divergence. His Theorem~1.6 bounds the dimension of points
admitting a limit of low entropy, and Corollary~1.7 gives dimension
zero for admission of a non-Haar ergodic law in the multiplicatively
independent case. In this case the entropy of a limit for multiplication
by $b_i$ equals $(1-\sg(\mu))\log b_i$ in matching units.
The exact low entropy spectrum in the doubling and tripling square
and its expansion near zero follow at the end of
Section~\ref{sec:two}.

The companion manuscript \emph{Singular mass in multiplicative
orbit averages} treats multiplier order, including thin layers and
Fourier bounds. We recover its full simplex spectrum in
Section~\ref{sec:max} and repeat the polynomial phase estimate
in Section~\ref{sec:equality} for general windows. The single-base
Fourier criterion of \cite[Theorem~1.1]{Partial} concerns a different
sampling problem. An unpublished manuscript, \emph{Simultaneous shrinking
targets on lines and graphs}, motivated the arithmetic counting
argument. All proofs needed from these calculations are included
here. For the square one has to determine \emph{where} the singular
mass occurs. We first give a result for joint laws without
rectangular geometry.

\section{The spectrum of a prescribed joint law}\label{sec:general}

Use logarithms to base two except where indicated. Choose pairwise
coprime integers $c_1,\ldots,c_k\ge2$ with
\[
 b_i=\prod_{j=1}^k c_j^{e_{ji}},\quad e_{ji}\in\Z_{\ge0},\qquad
 \ang_{ji}=e_{ji}\log c_j .
\]
One can always use primes. Omit unused rows. For coprime generators
we usually take $c_i=b_i$. The matrix $\ang$ has rank at least two.
For nonnegative vectors write $|a|=\sum a_j$. Rescaling the window
and reciprocally rescaling the sampling heights, we can and do suppose
$|\ang z|\le1$ on $\overline W$.

Let the real scales $n$ run through a fixed sequence tending to
infinity. We allow repetitions and impose no condition on the gaps.
The joint empirical measures are
\[
   \Lambda_n(x)=n^{-d}\sum_{u\in nW\cap\Z^d}\delta_{(u/n,b^u x)} .
\]
A finite measure $\lambda$ is \emph{attainable} if
$\Lambda_n(x_n)\to\lambda$ along some subsequence, with the
starting point allowed to vary. Such a measure has a disintegration
\[
    \lambda(\dd z,\dd y)=\Ind_W(z)\dd z\,\nu_z(\dd y),\qquad
    E_\lambda=\{z\in W\mid\nu_z\ne\haar\}.
\]
Each conditional law is invariant under all the generators, up to
a common null set. Indeed a unit coordinate shift changes only
$o(n^d)$ terms at the boundary and changes the positions by $O(1/n)$.
Apply the resulting invariance to products of continuous tests.

\subsection{An optimization with simplices}

Work in $\Delta_0=\{a\in\R_{\ge0}^k:|a|\le1\}$. For $a\ge0$ and
$|a|<t\le1$ write
\[
 \Delta(a;t)=\{z:z_j\ge a_j,\ |z|\le t\},\qquad h=t-|a|.
\]
Call $a$ its corner, $t$ its top and $h$ its length. We allow
length zero in intermediate arguments. For a finite nonempty set of
indices $J$ put
\[
 T_J=\max_{i\in J}t_i,\qquad g_J=\sum_j\min_{i\in J}a_{ij},\qquad
 H_J=\sum_{i\in J}h_i .
\]
Thus $T_J-g_J$ is the length of the smallest simplex of this form
containing the indexed ones. Set $H_\varnothing=T_\varnothing=0$.

\begin{definition}\label{def:pack}
A finite or countable family $\cov$ of positive length simplices
is admissible if
\begin{equation}\label{eq:pack}
          H_J\le T_J-g_J\qquad(\varnothing\ne J\subset\cov
                                     \text{ finite}).
\end{equation}
It covers a region $E$ of parameter space if
$\ang z\in\bigcup\cov$ for almost every $z\in E$.
Its cost is $\sup_J H_J/T_J$ over these subfamilies, with empty
cost zero. Write $\Gamma(E)$ for the infimum of the costs of
admissible covers.
\end{definition}

The full simplex gives cost at most one. An admissible family has
disjoint interiors, by the two-element inequality. All its boundary
preimages are null since $\ang$ has no zero row. The sum of its
lengths is at most one. These conditions matter even when the
region of observation lies in a proper subspace in height coordinates.

\begin{theorem}\label{th:prescribed}
For an attainable $\lambda$,
\[
 \di\{x:\Lambda_n(x)\text{ accumulates at }\lambda\}
                     =1-\Gamma(E_\lambda).
\]
The packing dimension is one. When $\Gamma>0$ the critical
Hausdorff measure is infinite in every open interval. At $\Gamma=0$
the set has full Lebesgue measure.
For any collection of attainable targets one can require all of
them as accumulation points, replacing $\Gamma$ by the supremum
of their costs. The systems of generators, windows and sampling
sequences may differ across a countable family of such collections.
\end{theorem}

Thus among attainable targets only the location of the departure
from $\haar$ enters this formula. Attainability is a genuine
qualification. We do not assert that arbitrary measurable fields
of invariant probabilities are attainable.

\subsection{Lower and upper rates}

Write $K_l^A(x)$ for the prefix-free complexity of the first
$\lfloor l\rfloor$ binary digits of $x\in[0,1)$, relative to an
arbitrary fixed oracle $A$. Use the terminating expansion at
dyadic points. Suppress $A$ when it is empty. The lower and upper
rates $\ubar^A(x),\obar^A(x)$ are the liminf and limsup of
$K_l^A(x)/l$. We use the usual universal machine convention.
Changing machines affects lengths by $O(1)$. Only elementary
counting properties of descriptions will be needed.

For an admissible family put, on $[0,1]$,
\begin{align}
 H(t)&=\sum_{t_i\le t}h_i,\qquad
 \RR(t)=\min_{t\le w\le1}(w-H(w)),\label{eq:clock}\\
 \WW_r(t)&=\min_{0\le u\le t}\big(ru+\RR(t)-\RR(u)\big).
                                                        \label{eq:rateclock}
\end{align}
The first minimum exists by lower semicontinuity. Both $\RR$ and
$\WW_r$ are nondecreasing and 1-Lipschitz. For a finite family
one can draw $\RR$ by putting intervals of lengths $h_i$ as late
as possible before the respective deadlines $t_i$, keeping them
disjoint in order of deadline. Time runs at unit speed off the
intervals and stops on them. The second function runs on the same
time schedule subject to the additional constraint of lying below
$rt$. We prove these facts in Section~\ref{sec:stop}.

\begin{theorem}\label{th:rates}
Let the targets and systems be as in Theorem~\ref{th:prescribed}.
For $0\le s\le r\le1$, the following is necessary and sufficient
for some single starting point to have all the required accumulation
points and to satisfy $\ubar=s$, $\obar=r$.
Each target must admit an admissible cover of $E_\lambda$ with
\begin{equation}\label{eq:feasible}
                          \WW_r(t)\ge st\qquad(0\le t\le1).
\end{equation}
When this holds, the set of such points has Hausdorff dimension $s$
and packing dimension $r$. It has infinite $\HH^s$ measure in
every open interval if $s<1$, and full Lebesgue measure if $s=1$.
Necessity holds already for $\ubar^A\ge s,\ \obar^A\le r$ with
any fixed oracle $A$.
\end{theorem}

For $r=1$ the requirement is exactly $H(t)\le(1-s)t$ for all $t$,
or cost at most $1-s$. We can therefore deduce
Theorem~\ref{th:prescribed} from Theorem~\ref{th:rates}. We include
some details about the endpoints and attainment below.

\begin{lemma}\label{lem:compact}
The infimum defining $\Gamma$ is a minimum. The empty family is
optimal at cost zero, which occurs exactly for a null region.
\end{lemma}

\begin{proof}
Order each cover by decreasing length and pad by zero lengths.
After extraction every entry converges. All the finite inequalities
pass to the limit. On any fixed bounded parameter set the inverse
image of a simplex of length $h$ has volume $O(h^2)$, by fixing
all but two parameters corresponding to independent columns of
$\ang$. The entries past the first $l$ therefore cover volume
$O(1/l)$, uniformly. Indicators of the first $l$ converge almost
everywhere, ignoring faces. This proves the covering property after
discarding zero lengths and gives both assertions.
\end{proof}

\section{The covering principle}\label{sec:guide}

We isolate the passage from microscopic observations to macroscopic
simplices. We use a sequence $n\to\infty$ of real numbers, starting
points $x_n$ and auxiliary oracles $A_n$. They can be arbitrary in
this section. Write
\[
 y_n(a)=\left\{\prod_{j=1}^k c_j^{\lfloor a_j/\log c_j\rfloor}x_n\right\},
 \qquad
 D(a,t)=t-|a|-K_{t-|a|}^{A_n}(y_n(a)),\qquad
 D_l(a)=D(a,|a|+l).
\]
Lengths in $D$ are in bits. We often suppress the dependence on $n$.
We can pass to a subsequence on which
\begin{equation}\label{eq:mac}
       n^{-1}D(na,nt)\ \longrightarrow\ \cD(a,t)
\end{equation}
locally uniformly on the space of simplices.
Call a simplex \emph{full} when $\cD(a,t)=t-|a|$, so its corner
observation to the indicated precision takes $o(n)$ bits to describe.

Fix integers $R=R_n\to\infty$ with $R=o(n)$. A site $u$ is marked
only if $b^u x_n$ lies in a list of $2^{o(R)}$ arcs of length
$O(2^{-R})$. A single list is used at each $n$. We suppose
that the dyadic cells at resolution $R$ meeting the arcs can be
listed, given $R$ and $A_n$, with $o(R)$ further bits. In particular
one may store the list in $A_n$.

\begin{theorem}[Covering principle]\label{th:cover}
Assume \eqref{eq:mac} and suppose
\[
     n^{-d}\sum_{\substack{u\in nW\cap\Z^d\\ u\ \mathrm{marked}}}
          \delta_{u/n}\longrightarrow f(z)\dd z .
\]
Then $\{f>0\}$ has an admissible cover by full simplices.
Every finite subfamily of this cover contained in a simplex
$\Delta$ has sum of lengths at most $\cD(\Delta)$.
\end{theorem}

There are two very different scales in this assertion. A joint limit
allows one to take $R$ increasing arbitrarily slowly. At the other
end we have to combine a fixed but arbitrarily large family of
observations with precision proportional to $n$. Neither a local
test at one scale nor an estimate with an $o(1)$ error at every
scale would suffice.

Here is the structure of the proof.
\begin{enumerate}
\item Two intersecting observations whose new multipliers are
coprime satisfy an inequality with logarithmic error in their
\emph{relative} size. An arbitrary fixed admissible family satisfies
an additive inequality with sublinear error. We prove the latter
by counting simultaneous approximations with rational denominators.
\item On dyadic grids we use two directional differences of $D$.
Their total expected variation is bounded. Each fine difference
is dominated by a function of just one coordinate of the finer grid.
A packing argument detects a positive density of large upward
jumps at a bounded earlier depth.
\item A finite tree estimate for $(X-c)_+^2$ then forces unit loss
of information wherever $f>0$. A final selection on an integral
grid yields the covering. The argument uses two-dimensional
slices even if there are many generators and many more primes.
\item Conversely, for a strict finite family a lattice calculation
allows arbitrary translations of the target intervals.
Conditioning descriptions on these translations rules out
any additional singular mass off the selected simplices.
A tree of binary prefixes gives the two rates in
Theorem~\ref{th:rates}.
\end{enumerate}

\section{Counting integral vectors with several absolute values}\label{sec:count}

We include the counting argument to specify the uniformity needed
when the observation resolution varies. Its Diophantine input is
Schlickewei's subspace theorem in the integer-vector form
\cite[Theorem~2.3]{Bilu}. We use $|p|_p=p^{-1}$.

Let $\pa$ be a finite set of primes and let $S=\pa\cup\{\infty\}$. At each $v\in S$ take a fixed finite
spanning list of forms on $\Q^k$, real algebraic at infinity and
rational at finite places. Give each form $L$ a weight $w_{Lv}$.
Assume all finite-place weights are nonpositive. Define
the weight of a rational subspace $V$ as follows. At each place
choose a basis of the dual of $V$ from the restricted forms, of
minimum sum of weights. Extend scalars at the real place if necessary.
Write $\omega(V)$ for the sum of these minima over the places, with
$\omega(0)=0$. We count
the vectors in
\begin{equation}\label{eq:body}
  \mathcal B_n=\{y\in\Z^k: |L(y)|_v\le
                2^{n w_{Lv}+o(n)}\text{ for every listed form}\}.
\end{equation}
The errors may be different for the finitely many inequalities.

\begin{lemma}\label{lem:count}
For the data in \eqref{eq:body},
\begin{equation}\label{eq:count}
             \log\#\mathcal B_n
                =n\max_{V\subset\Q^k}\omega(V)+o(n).
\end{equation}
If $W$ is a maximizer and every strictly larger rational subspace
has smaller weight, then $\mathcal B_n\subset W$ eventually.
This inclusion persists if the real weights are all increased by
a sufficiently small fixed positive amount.
\end{lemma}

\begin{proof}
First suppose all nonzero rational subspaces have strictly negative
weight. If nonzero solutions occur along a subsequence, take a rational
space $U$ of least dimension containing infinitely many of them,
one at each of infinitely many levels. Pass to these levels.
Use coordinates from a basis of the lattice $U\cap\Z^k$.
The sup norm in these coordinates is at most $2^{Cn}$ since the
real forms span. Choosing a minimum-weight restricted basis at
each place, the product of the absolute values is at most
$2^{-c n}$ for some $c>0$. In dimension one this contradicts
the product formula for a nonzero integer, up to fixed factors
from the forms. In higher dimension Schlickewei's theorem places
all these vectors, after a finite initial segment, in finitely
many proper rational subspaces of $U$, a contradiction. We have used
$2^{-cn}\le\|y\|_\infty^{-c/C}$ in the chosen coordinates.

We record the quotient operation. On a fixed rational subspace $W$
choose at each place a minimum-weight restricted basis $I_v$.
From each remaining form subtract the linear combination of $I_v$
which agrees with it on $W$. Only forms of no greater weight are
needed, since a nonzero coefficient allows basis exchange.
Keep the original weights on the resulting forms. Those outside
$I_v$ now descend to the quotient, with the bounds
\eqref{eq:body} up to bounded factors and the indicated $o(n)$.
The operations and their inverses preserve the span of the forms of
weight at most $l$ for every $l$. These ranks determine the minimum
basis weight by the greedy choice of a basis in increasing order.
For $U\supset W$ the retained forms of $I_v$ are independent
modulo the forms vanishing on $W$. It follows that
\begin{equation}\label{eq:quot}
              \omega_{\rm quot}(U/W)=\omega(U)-\omega(W).
\end{equation}
One may use fixed integral linear combinations as coordinates of
the quotient, so the projected integer vectors have integer coordinates.
Equation~\eqref{eq:quot} and the negative-weight case prove the
inclusion assertion. There are only finitely many differences of
basis weights. A small real-weight increase preserves negativity on
the quotient, since it adds the increase times $\dim(U/W)$.

For the counting upper bound use induction on $k$, the assertion
being immediate in dimension zero. Choose $W\ne0$ maximizing
$M=\omega(W)/\dim W$. We may suppose $M\ge0$.
On $W$ shrink every real bound by $2^{-(M+\eps)n}$, for fixed
$\eps>0$. All nonzero subspaces of $W$ now have negative weight,
so there is eventually no nonzero integral point in this smaller body.

In each fiber over the quotient, differences satisfy the finite
bounds by the ultrametric inequality. Their real components lie
in twice the symmetric convex body cut out on $W_\R$ by the original
real bounds. After translating the fiber by one of its points, pack
about each translated point a copy of this real body scaled by
$\tfrac12 2^{-(M+\eps)n}$. These copies are disjoint by the preceding
paragraph and lie in three times the body. Volume comparison gives at
most $6^{\dim W}2^{(M+\eps)n\dim W}$ points per fiber. Apply induction
to the quotient and use \eqref{eq:quot}. The resulting upper exponent
is at most
\[
 \omega(W)+\eps\dim W+\max_{U\supset W}(\omega(U)-\omega(W)).
\]
Let $\eps\downarrow0$.

For the lower bound take any rational $V$, of dimension $j>0$,
and work in lattice coordinates as above. Let $b_v$ be its
basis weight at $v$. Impose the minimum-weight basis inequalities
with each weight reduced by $\eps$. All other inequalities follow
for large $n$ by basis exchange and fixed coefficients. At infinity
take half the resulting parallelepiped, whose volume is
$\gg 2^{n(b_\infty-j\eps)}$. At a finite place $p$, after clearing
fixed denominators, the basis conditions are congruences with
product of moduli $\ll 2^{n(-b_p+j\eps)}$. Thus the intersection
lattice in $\Z^j$ has covolume at most the product of these bounds
over the finite places. Some translate of the half parallelepiped
contains at least its volume divided by this covolume in lattice points,
by averaging over a fundamental domain. Subtract one of them to get
points satisfying \eqref{eq:body}. This gives exponent at least
$\omega(V)-|S|j\eps$. The zero space supplies exponent zero.
Letting $\eps$ decrease proves \eqref{eq:count}.
\end{proof}

\section{Simultaneous approximations and local counts}\label{sec:forms}

Fix a finite nonempty admissible family $I$. In this section write
$H=H_I$ and allow the common final time $T\ge T_I$ to be arbitrary.
For $0\le v\le T$ define
\[
  R_T(v)=\min_{v\le w\le T}\left(w-\sum_{t_i\le w}h_i\right).
\]
In particular $R_T(0)=0$. Suppose the positive integers $Q_i$ have
the form
\[
  Q_i=\prod_{j=1}^k c_j^{m_{ij}},\qquad
               m_{ij}\log c_j=na_{ij}+o(n).
\]
In the lattice $\prod_{i\in I}Q_i^{-1}\Z$ consider the constraints
\begin{equation}\label{eq:lattice}
 |X_i|\le 2^{-n\min(v,t_i)+o(n)},\qquad
 |X_i-X_l|\le 2^{-n\min(t_i,t_l)+o(n)}\quad(i\ne l).
\end{equation}

\begin{lemma}\label{lem:lattice}
For $0\le v\le T_I$ the number of solutions of \eqref{eq:lattice}
is at most
\[
                2^{n(T_I-H-R_{T_I}(v))+o(n)} .
\]
At $v=0$ with strict inequality in \eqref{eq:pack} for all
$|J|\ge2$ and $H_J<T_J$ for all nonempty $J$, the whole space
is the unique maximizing space of Lemma~\ref{lem:count} in the
coordinates described below, with weight $T_I-H$.
\end{lemma}

\begin{proof}
Before clearing denominators, the coordinate form $X_i$ has weight
\[
          a_{ij}\frac{\operatorname{ord}_p(c_j)\log p}{\log c_j}
               \quad\text{at }p\mid c_j .
\]
The finite places are exactly the primes dividing the $c_j$.
Multiply the vector by the least common multiple of the $Q_i$.
It is then integral and the finite-place weights become nonpositive.
At each place this changes the weights of all forms there by a common
amount. The sum of these changes over the places is zero, by the
product formula. The indicated exponents at the finite places are
understood with the precise rounding that enforces divisibility.

On a nonzero rational subspace $U$, let $S$ index the coordinate
forms vanishing on $U$. Fix a coordinate basis of its dual. Color
each remaining form by the last position at which its expansion
in the basis is nonzero. Any one choice per color is a basis by
triangularity. For each color class $B$, the finite places together
contribute at most $g_B$, by choosing a coordinate of minimum weight
in that color separately at each place.

At the real place take a coordinate of largest $t_i$ in each color.
Keep the highest of these representatives and subtract it from all
the others. For the highest representative use either its own bound
or its difference from a vanishing coordinate of largest $t_i$ in
$S$, whichever is stronger. Thus
\begin{equation}\label{eq:color}
 \omega_v(U)\le
 \big(T_{I\setminus S}-\max(v,T_S)\big)_+
                 -\sum_{B\ \mathrm{color}}(T_B-g_B).
\end{equation}
If the positive part vanishes this is at most zero. Otherwise
$T_{I\setminus S}=T_I$ and, putting $w=\max(v,T_S)$, we get
\[
 \omega_v(U)\le T_I-w-H_{I\setminus S}
               \le T_I-H-R_{T_I}(v).
\]
The final bound is nonnegative by using $w=T_I$ in the minimum.

For the full space at $v=0$ the finite weights sum to
$\sum_i(t_i-h_i)$. A cheapest real basis has weight
$T_I-\sum_i t_i$. Indeed, below the threshold $-x$ for $x\ge0$
the differences have rank $(\#\{i:t_i>x\}-1)_+$, attained by
the star at the highest coordinate. This gives $T_I-H$.
If $U$ is proper and $S$ is empty, some color contains two or
more indices, so the bound is strict under the stated hypotheses.
If $S$ is nonempty, use $H_S<T_S$ or the nonpositive bound.
The zero space gives zero, strictly less than $T_I-H$.
\end{proof}

\begin{corollary}\label{cor:words}
Given arbitrary offsets $\theta_i\in\T$, call $x$ a hit if
\begin{equation}\label{eq:sim}
               \|Q_i x-\theta_i\|_{\T}\le 2^{-nh_i+o(n)}
                  \qquad(i\in I).
\end{equation}
In any interval of length $O(2^{-nv})$, $0\le v\le T$,
the number of binary words of length $\lfloor nT\rfloor$
meeting the hit set is at most
\begin{equation}\label{eq:words}
                          2^{n(T-H-R_T(v))+o(n)}.
\end{equation}
The bound is uniform in the offsets and interval, and in $v$ if
the errors in the hypotheses are uniform.
\end{corollary}

\begin{proof}
Write $x$ within $2^{-nt_i+o(n)}$ of $(j_i+\theta_i)/Q_i$ for each
$i$. Subtract the tuple for one fixed hit in the interval.
The resulting vector satisfies \eqref{eq:lattice}. For $v\le T_I$
each tuple leaves at most $2^{n(T-T_I)+o(n)}$ words, by using
a highest coordinate. Here $R_T(v)=R_{T_I}(v)$. For $v>T_I$ one
just counts words in the interval, since $R_T(v)=v-H$.
The uniform statement follows by passing to a convergent
subsequence of any proposed exceptional sequence of $v$'s and
absorbing the change into the $o(n)$ terms.
\end{proof}

At a smaller precision $nw$, $v\le w\le T$, we will use the following
consequence repeatedly. In a given $nv$-bit cell at most
\begin{equation}\label{eq:branch}
                  2^{n(R_T(w)-R_T(v))+o(n)}
\end{equation}
of its $nw$-bit descendants meet the hit set. Take a minimizer
$w'\ge w$ in $R_T(w)$, keep just the tests with $t_i\le w'$, and
apply \eqref{eq:words} with final time $w'$. The minimum on $[v,w']$
already equals $R_T(v)$. If the truncated list is empty the
bound follows from $R_T(w)-R_T(v)=w-v$.

\section{Information on a simplex}\label{sec:deficit}

\subsection{Precision and uniformity}

A nonnegative integer $l$ costs $O(\log(2+l))$ bits in a
self-delimiting format. A binary word of length $l$ can be given
literally with this overhead. All constants below are independent
of the oracle. For nested simplices $S'\subset S$ of lengths
$h'\le h$ we have
\begin{equation}\label{eq:lip}
 -O(\log(2+h))\le D(S)-D(S')\le h-h'+O(\log(2+h)).
\end{equation}
Here and in this section the arguments of $D$ are in bits.
For a change of the top we may truncate or append binary digits.
Moving a corner inwards with the top fixed amounts to multiplying
by an integer $Q$ whose logarithm is the height change up to $O(1)$.
A parent cell specifies the child cell up to bounded ambiguity.
For the reverse direction give the inverse branch in at most
$\log Q+O(1)$ bits, and resolve another bounded ambiguity.
Only the \emph{increments} of the rounded exponents are encoded.
They are $O(1+h)$ even if the corner itself is very far from zero.

These comparisons, also applied inside a common enclosing simplex,
give \eqref{eq:mac} along a subsequence by a diagonal argument on
a countable dense set. The limit is continuous and lies between
zero and the length. Every subsimplex of a full simplex is full.
For fixed $n$ all the functions integrated below are measurable,
as can also be seen directly from the floors defining the words.

\subsection{A two-piece inequality with a summable error}

If $v,w\ge0$ have disjoint coordinate supports and
$t\ge t'\ge |a+v+w|$, then
\begin{equation}\label{eq:super}
 D(a,t)+D(a+v+w,t')
   \ \ge\ D(a+v,t)+D(a+w,t')-O(\log(2+t-|a|)).
\end{equation}
This also applies when one of the displacements is zero.

\begin{proof}
Put $y=y_n(a)$, $h=t-|a|$. The multipliers for the two displacements
are coprime integers $P,Q$ by the disjointness. Their product is
the multiplier to the common corner. The two middle words specify
$\{Py\},\{Qy\}$ to errors at most constant multiples of
$2^{-t+|a+v|}$ and $2^{-t'+|a+w|}$, respectively.
From either we recover the word at the intersection up to $O(1)$
choices. Conversely
\[
                  Q\{Py\}-P\{Qy\}
\]
is an integer determined up to $O(1)$ choices by the two words.
Given the integer, coprimality determines the branch
$\lfloor Py\rfloor$ modulo $P$, hence exactly. The first word now
determines the original $h$-bit word up to $O(1)$ choices.

For completeness let $U,V$ be the middle words, and $B$ the
intersection word. We have
\[
 K(U,V)\le K(U)+K(V)-K(B)+O(\log(2+h)).
\]
Indeed, for the $U$ description enumerate all outputs of programs
of at most $K(U)$ bits, attaching their possible intersection
words. All relative exponents and lengths cost $O(\log(2+h))$.
If $B$ occurs on $M$ distinct outputs, the words occurring on
at least $2^{\lfloor\log M\rfloor}$ outputs comprise a list of at
most $O(2^{K(U)}/M)$ entries, effectively enumerable. Thus
$\log M\le K(U)-K(B)+O(\log(2+h))$. Given $B$, send the index
of $U$ in its list, and do the same for $V$. The bounds apply
unchanged with the common oracle. The word lengths in
\eqref{eq:super} balance, giving the claim.
\end{proof}

In particular a directional difference in $D$ increases when the
top increases, and decreases when the other corner coordinates
increase with the absolute top fixed, up to the displayed error.
For every $w\ge0$ with $|w|=l$ we also have
\begin{equation}\label{eq:adj}
       D_{l+h}(a)\ge D_l(a)+D_h(a+w)-O(\log(2+l+h)).
\end{equation}

\subsection{An arbitrary finite configuration}

\begin{lemma}\label{lem:glue}
For an admissible finite family of subsimplices of $S$,
\begin{equation}\label{eq:glue}
                      \cD(S)\ge\sum_i\cD(\Delta_i).
\end{equation}
Before taking the limit the same inequality holds for $D$ with
an error $o(L)$ on a dilation by $L\to\infty$ of a fixed finite
configuration. The estimate is uniform over translations of the
parent corner in the positive orthant, starting points and oracles.
\end{lemma}

\begin{proof}
Move the origin to the parent corner, subtracting the height of
that corner from all tops. This preserves \eqref{eq:pack}.
Use the parent observation as starting point and let the relative
rounded multipliers to the children be $Q_i$. The hypotheses of
Section~\ref{sec:forms} hold with $n=L$, the original unscaled
relative coordinates, and bounded rounding errors. The child words
give the offsets to within their cell lengths. By
\eqref{eq:words} at $v=0$, these words leave at most
$2^{L(T-H)+o(L)}$ possibilities for the parent word, where $T$
is the unscaled parent length. The possible words can be listed
from the rounded lengths and exponents by intersecting rational
intervals and their inverse images. In particular no constant from
the subspace theorem has to be computed. Encode the parent by
the child descriptions, these $O_I(\log(2+L))$ bits of parameters
and the index in the list. Subtract the lengths and divide by $L$.
\end{proof}

We emphasize the distinction between the errors.
We will sum \eqref{eq:super} over dyadic scales. We apply
Lemma~\ref{lem:glue} at each of finitely many fixed relative
configurations in a detection argument. Its sublinear errors
are never summed over a growing number of scales.

\section{Selection on an integral grid}\label{sec:selection}

The following observation will be used twice, in different dimensions.
For a finite family of simplices of common length $h$ assume the
corners belong to one translate of $h\Z^k$. This is the only
integrality needed.

\begin{lemma}\label{lem:select}
Choose an inclusion-maximal admissible subfamily $I$. It can be
partitioned into blocks $B$ such that the following assertions hold.
\begin{enumerate}
\item The enclosing simplex $S_B$ of each block has length $h\#B$.
\item The simplices $S_B$ cover all the original simplices, including
those not selected. Distinct $S_B$ are disjoint, even on their faces.
\item The family of $S_B$ satisfies \eqref{eq:pack}.
\end{enumerate}
\end{lemma}

\begin{proof}
For $J\ne\varnothing$ let $r(J)=(T_J-g_J)/h$. This is an integer,
is monotone under inclusion and is one on singletons.
For intersecting $J,K$ we have
\[
              r(J\cup K)+r(J\cap K)\le r(J)+r(K).
\]
Indeed each term in the width is a maximum of a coordinate or
its negative, and maxima satisfy this inequality.
Call $J\subset I$ tight if it is nonempty and $r(J)=\#J$.
Two intersecting tight sets have tight union by admissibility.
Thus the maximal tight sets partition $I$.

If an unselected member $i$ is added there must be a violation
on $\{i\}\cup J$, $J\subset I$ nonempty. Integrality gives
\[
                 \#J\le r(J)\le r(J\cup\{i\})<\#J+1 .
\]
Equality of widths forces equality of every enclosing face, so
$i$ is covered. For any set of blocks, the width of the union of
their hulls equals that of the union of their members. This proves
the third assertion. For two distinct maximal blocks the inequality
is strict, since equality would make their union tight. Two
intersecting closed simplices have enclosing length at most the
sum of their lengths, proving disjointness.
\end{proof}

One convenient way to see the last identity is to use the face
coordinates $(t,-a_1,\ldots,-a_k)$ of a simplex. Its length is
their sum, the enclosing faces are the coordinatewise maxima, and
the coordinatewise minima have nonnegative sum exactly when the
two simplices intersect. On taking limits we will only retain
disjointness of the interiors.

We record also a projection rule. Put the lower coordinates into
two nonempty groups and replace each group by its sum, leaving the
top unchanged. For every subfamily the projected width is at most
the original width since the minimum of a sum dominates the sum
of the minima. Thus admissibility after projection suffices for
admissibility before projection. We do not need the converse.

\section{Two directions on a tilted plane}\label{sec:tilt}

\subsection{The choice of plane}

Select a two-plane in the range of $\ang$ which contains a
strictly positive vector. For example start with the sum of the
columns and a column independent of it. Its intersection with
the nonnegative orthant is a pointed two-dimensional cone.
On each boundary ray some coordinate vanishes which is positive
on the other ray, since their positive span contains a strictly
positive vector. Use vectors on the two rays and write
\[
          u=P+R,\qquad v=Q+S.
\]
Here $P$ is the restriction of $u$ to the zero coordinates of $v$,
and $Q$ the restriction of $v$ to the zero coordinates of $u$.
Normalize $|P|=|Q|=1$. The remaining parts satisfy
$R\le C v,\ S\le C u$ coordinatewise for some fixed $C$.
We use these directional letters locally in the plane argument.

Choose lifts of $u,v$ to parameter space and complete them to
a basis there. Work on a closed rectangular window $J$ in these
coordinates strictly inside the open positive orthant of parameters.
We can enlarge $J$ slightly a fixed number of times. Such windows
suffice for local estimates. We give the first two coordinates of the
parameter space the names horizontal and vertical. Actual calculations
with $D$ are at $a=n\ang z$ for $z\in J$. A displacement $Lu$
in $a$ is implemented by the horizontal translation $L/n$ in $z$,
even though the lift itself may have negative components.

Use scales $L=L_0 2^{-j}$, $0\le j\le N$, with $L_0/n$
sufficiently small and $L_N\to\infty$. Write $\av{\,\cdot\,}$
for the average on $J$, and set
\[
           d_L(a)=D_L(a)/L,\qquad
           e_L=\frac{\log(2+L)}L+\frac Ln .
\]
All relevant normalized quantities are bounded. Integrating a
translate by $O(L/n)$ changes their averages by $O_J(L/n)$,
with the bound for the translation fixed. We call an error
summable if its absolute values summed over these scales are
bounded independently of $n,L_0,N$. The errors $e_L$ are summable,
and the first term in $e_L$ has sum tending to zero.

\subsection{Means at different lengths}

For any fixed positive $\alpha,\beta$,
\begin{equation}\label{eq:means}
    \sum_L|\av{d_{\alpha L}}-\av{d_{\beta L}}|\ll 1 .
\end{equation}
To see this, put $F(l)=\av{D_l}$. On any interval $[0,C_0L]$ this
function is midpoint convex up to $O_{C_0}(L e_L)$. Indeed, if
$0\le l-s\le l+s\le C_0L$, take $w=s u/|u|$. Moving the corner
with the top increment fixed in \eqref{eq:super} gives
\[
 D_{l+s}(a)-D_l(a)\ge D_l(a+w)-D_{l-s}(a+w)-O_{C_0}(\log(2+L)).
\]
Average, using the translation estimate. On any subinterval the
supremum of the excess over linear interpolation at the endpoints
is at most half itself plus the midpoint error, by writing any
point as the midpoint of an endpoint and another point in the
interval. Also $F(0)=O(1)$. Consequently for $\alpha\le\beta$
\[
                 \av{d_{\alpha L}}\le\av{d_{\beta L}}+O(e_L).
\]
For dyadic ratios the sum of the signed differences telescopes,
and the negative parts in the increasing direction have summable
bound. Sandwich a general ratio between fixed dyadic multiples
to obtain \eqref{eq:means}.

\subsection{Removing the shared coordinates}

For $w\ge0$ and $h\ge |w|$ define
\[
 Z_w(a,h)=\frac{D(a,|a|+hL)-D(a+Lw,|a|+hL)}{L}.
\]
The denominator is always $L$. For $w=u$ or $v$ the shift stays
on the parameter plane. Hence
\begin{equation}\label{eq:plane}
 \av{Z_w(\cdot,h)}=
 h\av{d_{hL}}-(h-|w|)\av{d_{(h-|w|)L}}+O(e_L)
 =|w|\av{d_L}+\epsilon_L ,
\end{equation}
where zero-coefficient terms are omitted and $\epsilon_L$ is
summable. For $w=P$ or $Q$ the shifted corner may be off the
plane, so this computation need not apply.

\begin{lemma}\label{lem:private}
For every fixed $h\ge1$,
\begin{equation}\label{eq:exclusive}
   \sum_L\av{|Z_P(\cdot,h)-d_L|+|Z_Q(\cdot,h)-d_L|}\ll_h1 .
\end{equation}
\end{lemma}

\begin{proof}
We prove the estimate for $P$. First $Z_P(a,h)\ge d_L(a)-O(e_L)$
by \eqref{eq:adj}. To bound its mean from above set $H=h+C|v|$.
Split the increment $u$ at $R$, keeping the absolute top fixed.
Because $R\le Cv$ and $v$ is disjoint from $P$ in coordinates,
\begin{align*}
 Z_u(a,H)
   &=Z_R(a,H)+Z_P(a+LR,H-|R|)\\
   &\ge |R|d_{|R|L}(a)+Z_P(a+CLv,h)-O(e_L).
\end{align*}
We used \eqref{eq:super} and omitted the first term if $R=0$.
The last shift is on the plane. Average, then apply
\eqref{eq:means} and \eqref{eq:plane}. Since $|u|-|R|=1$ we
obtain the upper bound for the mean with a summable error.
The pointwise lower bound completes the proof.
\end{proof}

For example $6,10$ give a surface in the three coordinates
of $2,3,5$. On this surface measuring one of the two exclusive
prime increments generally requires a point off the surface.
The comparison above replaces that point with an observation
further along the other ray.

\subsection{Translations and changes of scale}

Keep the integration window $J$ fixed. For $\xi_L,\zeta_L$
bounded by a fixed constant,
\begin{align}
 \sum_L\av{|d_L(a+L(\xi_L u+\zeta_L v))-d_L(a)|}&\ll 1,
                                                      \label{eq:move}\\
 \sum_L\av{|d_{2L}(a)-d_L(a)|}&\ll 1.                   \label{eq:levels}
\end{align}
For a positive shift $\zeta_L\le C_1$ use \eqref{eq:super} twice to
obtain
\[
  Z_P(a+L\zeta_L v,1)
      \le Z_P(a,1+C_1|v|)+O(e_L).
\]
By Lemma~\ref{lem:private} on a slightly larger fixed window,
the positive parts of $d_L(a+L\zeta_L v)-d_L(a)$ have summable
integrals. The signed means are $O(L/n)$, so the absolute
differences also have summable integrals. Reverse the translation
for negative shifts and use $Q$ for horizontal shifts. The bound
is uniform in the sequence of shifts. Finally, \eqref{eq:adj}
gives
\[
       2d_{2L}(a)\ge d_L(a)+d_L(a+Lu/|u|)-O(e_L).
\]
Use \eqref{eq:move} for the negative part and \eqref{eq:means}
for the signed means. This proves \eqref{eq:levels}.

\subsection{Readings on the squares}

On each two-dimensional slice of $J$ put a nested grid of squares
of side $L/n$ in the two chosen parameters. Translate the coarsest
grid uniformly in its fundamental square. A square with lower
corner mapping to $a$ has three readings
\begin{equation}\label{eq:read}
             d=d_L(a),\quad X=Z_P(a,H_0),\quad Y=Z_Q(a,H_0),
             \qquad H_0=|u|+|v|.
\end{equation}
Clip each to $[0,1]$, at cost $O(\log(2+L)/L)$ by
\eqref{eq:lip}. A point takes the readings of its square.
Use area measure on all coarsest squares meeting the slice of $J$,
including each entire square. Integrate in the other parameters
and in the translation. Denote this integral by $\E$ in the next
few sections, allowing its total mass to be the volume so obtained.
Inside any square the conditional distribution is uniform.

Let subscripts $j$ increase from coarse to fine. Then
\begin{align}
 &\sum_{j=0}^N \E\big(|X_j-d_j|+|Y_j-d_j|\big)
  +\sum_{j<N}\E\big(|d_{j+1}-d_j|+|X_{j+1}-X_j|
                             +|Y_{j+1}-Y_j|\big)\ll_J1 .
                                                           \label{eq:var}
\end{align}
Indeed, for upper bounds enlarge $J$ slightly and use that
averaging a grid sum of corner values with cell area weights
over the translation is integration in the corner. At depth $j$
the coarsest translation is still uniform modulo the current
mesh. For any of the four child offsets apply
\eqref{eq:move} and \eqref{eq:levels}. The other terms follow
by \eqref{eq:exclusive} and the triangle inequality.

Fix a block of $l$ generations, with fine side $h/n$, $h=2^{-l}L$.
Let $x,y$ be its initial directional readings and $X,Y$ its two
final readings at a uniform descendant. There are functions
$U_i,V_j$ of the two independent descendant indices with
\begin{equation}\label{eq:envelope}
 X\le U_i,\quad Y\le V_j,\qquad
 \E_Q U\le x+e,\quad \E_Q V\le y+e,\qquad
 e=O_l\big(\log(2+L)/L\big).
\end{equation}
Here $\E_Q$ is conditional expectation in the starting square.
Conditionally on this square the bounds $U_i,V_j$ are independent.
The readings $X,Y$ need not be.
Indeed the first directional interval in the descendant starts
at $a+h(iu+jv)$ and has increment $hP$.
Its other corner coordinates have moved inwards from $a+hiP$
and its top is no higher than the parent top $t=|a|+H_0L$.
By \eqref{eq:super} its reading is bounded by
\[
     \frac{D(a+hiP,t)-D(a+h(i+1)P,t)}{h}
            +O\big(\log(2+L)/h\big).
\]
The average telescopes. The same argument with $Q$ in place
of $P$ gives the second bound. For one generation this shows
that each conditional mean increases by at most a summable
error whose sum tends to zero. We will need the independent
bounds also for much longer, fixed blocks.

\section{Detecting an increase at bounded depth}\label{sec:detect}

To use Lemma~\ref{lem:select} we need an integral mesh. Split
the lower coordinates into the support of $P$ and the rest, and
let $\pi$ take their two sums. Then
\[
              \pi u=(1,|R|),\qquad \pi v=(0,|v|).
\]
The projection is invertible on the chosen plane and preserves
total height.

In a block of $l$ generations take a fine corner $a+h(iu+jv)$
as in \eqref{eq:envelope}. Move it forward by $h\xi_{ij}v$,
$0\le\xi_{ij}<1/|v|$, so the second projected coordinate relative
to $\pi a$ is rounded up to a multiple of $h$. The first one is
already $hi$. Let $\widetilde d$ be the clipped short reading
$d_h$ there. Only this test uses the moved point.

\begin{lemma}[Detection]\label{lem:detect}
For each $\gamma,\theta>0$ there are integers $j_0,l_0$, $l_0>j_0$,
such that the following holds for each fixed $l\ge l_0$, at all
sufficiently large $L$ depending on $l$.
If in a starting square with short reading $d$ a proportion at
least $\theta$ of its generation $l$ descendants satisfy
$\widetilde d\ge d+\gamma$, then some square in the first $j_0$
generations has ordinary short reading at least $d+\gamma/3$.
\end{lemma}

\begin{proof}
Otherwise take counterexamples with $j_0\to\infty$, $l>j_0$,
and then, for each $l$, with $L$ arbitrarily large. Normalize
the starting square to the unit parameter square. Pass to a
subsequence with $d\to d_0$. The good descendant squares, filled
with density one, have a subsequential weak limit of density
$w\in[0,1]$ with integral at least $\theta$. For each fixed $l$
only finitely many relative configurations arise, including the
rounding. We take $L$ so large that the normalized error of
Lemma~\ref{lem:glue} is $o(1)$ along this sequence for all of
them, including gluing into any earlier square's short simplex.
The sum of any clipping errors weighted by the selected lengths
can be taken $o(1)$ as well.

Choose a density point of $\{w>0\}$ and a sufficiently small fixed
dyadic square of side $b$ containing it. Relative to its lower
corner, its short simplex meets the plane in the wedge
\[
           s u+t v,\qquad s,t\ge0,\quad |u|s+|v|t\le b .
\]
This lies in the square in plane parameters, with a fixed positive
fraction of its area. Thus $\{w>0\}$ occupies at least $1-\eps$
of the wedge in area, for any chosen $\eps>0$ if the square was
small enough. This uses density at the point, without requiring
the point itself to belong to the wedge.

Retain the good fine simplices, at their rounded corners, contained
in this short simplex. The loss near the faces is confined to
a strip of width $O(2^{-l})$. Project by $\pi$ and apply
Lemma~\ref{lem:select} to these integral cells of length $2^{-l}$.
The selected family is admissible in the original space.
The total length of its projected covering triangles is the
selected total length, at most $b$.

We claim its lower limit is at least $(1-\sqrt\eps)b$.
Indeed, take a subsequence realizing the lower limit, order the
covering triangles by decreasing lengths $b_i$, and pass to
limits entry by entry. Since $b_i\ge 2^{-l}$ for nonempty entries,
the area of the original fine squares whose rounded corners
are covered by entry $i$ is $O(b_i^2)$. Here we use the bounded
inverse on the plane, including the $O(2^{-l})$ move.
The tail beyond $K$ entries costs $O(b^2/K)$ in area.
For the first $K$ entries, their vanishingly small neighborhoods
lie eventually in any fixed neighborhood of the limiting entries.
Testing off those entries and letting $K\to\infty$ shows that
the limiting triangles cover $w$-almost all of the wedge after
projection, hence at least $1-\eps$ of its area.
The slice of this wedge at relative height $x\in[0,b]$ has
length proportional to $x$. A set of heights of length $y$
therefore carries at least the fraction $(y/b)^2$ of its area.
The heights missed by the triangles have length at most
$\sqrt\eps\,b$, and each triangle covers a height interval the
length of its side. This proves the claim. Using area in place
of height in this last step could lose a fixed factor for a
narrow wedge.

By \eqref{eq:glue} the earlier square has limiting lower reading
at least $(d_0+\gamma)(1-\sqrt\eps)$. Choose $\eps$ small.
This contradicts the failure of the conclusion at that fixed
depth, which is eventually less than $j_0$.
\end{proof}

There is no dependence of $j_0$ on the absolute position of the
starting square or on the oracle. In particular the use of the
subspace theorem in this argument requires no effective error term.

\section{A finite tree inequality}\label{sec:tree}

An upper bound on large positive jumps does not by itself control
a convex test. Small increases on most paths can be paid for by
large decreases on a few. The following estimate uses the fixed
branching number at each intermediate step. There is no bound
on the number of steps.

\begin{lemma}\label{lem:tree}
Let $0\le X_j\le1$ be readings on a finite rooted tree in which
each nonterminal vertex has $B$ equally likely children.
Write $x$ for the root value and $Z$ for the terminal value. Let
\[
 V=\E\sum|\Delta X|,\qquad
 e=\E\sum_j(\E_j X_{j+1}-X_j)_+
\]
along the random path, with $\E_j$ the conditional mean at the
current vertex. For $c\ge0$ let $\phi_c(t)=(t-c)_+^2$.
For $\delta>0$, an integer $m\ge1$ and $\eta=2^m\delta$,
\begin{equation}\label{eq:tree}
 \E\phi_c(Z)-\phi_c(x)
 \le \PP\{Z\ge x+\delta\}+2e+
              \left(\eta+\frac{4B+2}{m}\right)V .
\end{equation}
\end{lemma}

\begin{proof}
Put $Y_j=(x+\delta-X_j)_+$ and
$G(y)=\sum_{i=0}^{m-1}\min(y,2^i\delta)$.
For one vertex let $y$ be the current $Y$, let $z$ denote its
child value and let $e_0$ be the positive part of the local
increase in mean $X$. Thus $\E_j z\ge y-e_0$.
For each cutoff $r=2^i\delta\ge By$,
\[
      \E_j\min(z,r)\ge\min(\E_j z,r/B)\ge y-e_0 .
\]
Indeed, one child reaching the cutoff suffices. For smaller cutoffs,
\[
       y(\min(y,r)-\min(z,r))\le r|y-z|.
\]
Their sum of radii is at most $2By$. For $y=0$ the desired
inequality is immediate. Thus
\[
         G(y)\le \E_jG(z)+m e_0+2B\E_j|z-y|.
\]
The map from $X$ to $Y$ is 1-Lipschitz. Iterating and using
$G(\delta)=m\delta$ gives
\begin{equation}\label{eq:recover}
                m\delta\le \E G(Y_{\rm end})+m e+2BV.
\end{equation}

Let $v=(x-c)_+$. On every path
\begin{align}
  m(\phi_c(Z)-\phi_c(x))
     &\le 2v\big(m\delta-G(Y_{\rm end})\big)
             +(m\eta+2)|Z-x| \nonumber\\
     &\hspace{22mm}{}+m\Ind_{\{Z\ge x+\delta\}} .       \label{eq:leaf}
\end{align}
For $Z\ge x+\delta$ we have $G(Y_{\rm end})=0$.
Otherwise if $|Z-x|\le\eta$, use
$\phi_c(Z)-\phi_c(x)\le2v(Z-x)+|Z-x|^2$ and
$G(Y_{\rm end})\le mY_{\rm end}$.
In the remaining case $Z<x$, and
$G(Y_{\rm end})\le\eta\le |Z-x|$, which suffices since $v\le1$.
Take expectations and use \eqref{eq:recover} and $\E|Z-x|\le V$.
\end{proof}

\subsection{Two tests for the same jump}

In a block as in \eqref{eq:envelope}, use $x,y,d$ for the starting
readings and $X,Y,\widetilde d$ for the terminal ones, including
the rounding of Section~\ref{sec:detect}. Put
\begin{align*}
 A_0&=\E_Q|X-x|+\E_Q|Y-y|+2e,\\
 G_Y&=|x-y|+\E_Q|X-Y|,\qquad
 G_d=|x-d|+\E_Q|X-\widetilde d|.
\end{align*}
Here $e$ denotes the envelope tolerance in \eqref{eq:envelope},
not the sum of the one-step errors.
If $\PP_Q\{\widetilde d\ge d+\delta/2\}\le2\tau^2+D_0$ with
$\tau,D_0\ge0$, then
\begin{equation}\label{eq:switch}
 \delta^2\PP_Q\{X\ge x+\delta\}
  \le 2\delta(G_Y+G_d)+2\delta\tau A_0+\delta^2D_0.
\end{equation}
In fact the directional comparison gives the bound
$2\delta G_Y+2A_0^2$. Unless the two endpoint discrepancies
sum to at least $\delta/2$, the jump requires both $U-x\ge\delta$
and $V-y\ge\delta/2$. The envelopes are independent, and
\[
 \E_Q(U-x)_+=\E_Q(U-x)+\E_Q(x-U)_+
                      \le e+\E_Q|X-x|,
\]
with the corresponding inequality for $V$. The other comparison
gives $2\delta G_d+\delta^2(2\tau^2+D_0)$ by the same discrepancy
test. Use the first bound when $A_0\le\delta\tau$ and the second
otherwise. This proves \eqref{eq:switch}.

\section{From small arcs to full simplices}\label{sec:pass}

\subsection{Averaging the block endpoints}

Return to the translated grids. Divide the generations into
disjoint blocks of length $l$, averaging the initial generation uniformly
over $0,\ldots,l-1$. Use all complete blocks and omit the two
possible partial blocks. We integrate over the grid translations
and over $J$ with entire coarsest squares, as in \eqref{eq:var}.
Denote the sum over complete blocks with these averages by
$\sum^*$. A quantity attached to a starting square is weighted
by its area, so that conditional averages inside that square
can be used directly.

For every fixed $\delta>0$,
\begin{equation}\label{eq:sparse}
       \lim_{l\to\infty}\limsup_{n\to\infty}
             \sum\nolimits^*\PP_Q\{X\ge x+\delta\}=0 .
\end{equation}
Here and below $N\to\infty$ and $L_N\to\infty$ for fixed $l$.
All bounds are uniform for the sufficiently small ratios $L_0/n$
under consideration. To prove this, note first that
\[
     \sum\nolimits^* (G_Y+G_d)\ll 1/l,\qquad
     \sum\nolimits^* A_0\ll 1+o_{n\to\infty}(1)
               \quad(l\ \text{fixed}).
\]
For the first estimate every level is an endpoint with probability
at most $2/l$. Use \eqref{eq:var}. For the change to
$\widetilde d$ fix $(i,j)$, average the starting corners over the
grid translation and enlarge the window. The displacement in
\eqref{eq:move} at the terminal scale depends just on $(i,j)$ and
is uniformly bounded in units of that scale. Average the resulting
bounds with weights $4^{-l}$. The constants are independent of $l$.
For the second estimate use the total variation over disjoint
blocks and sum the envelope errors. With $l$ fixed these errors sum
to $o(1)$.

In \eqref{eq:switch} fix $\tau>0$. Apply Lemma~\ref{lem:detect}
with $\gamma=\delta/2$ and $\theta=2\tau^2$. For $l$ sufficiently
large and fixed, and then $n$ sufficiently large, we may take $D_0$
to be the indicator that some ordinary $d$ reading among the first
$j_0$ generations exceeds the starting one by at least $\delta/6$.
If so, the conditional expectation of the sum of the absolute
changes in $d$ over these $j_0$ generations is at least
$4^{-j_0}\delta/6$. Averaging the phase includes each step
among these early steps with probability at most $j_0/l$.
Thus $\sum^*D_0\ll_{\delta,\tau}1/l$ by \eqref{eq:var}.
Sum \eqref{eq:switch}, take the two limits and let $\tau$ decrease.
This proves \eqref{eq:sparse}.

Apply Lemma~\ref{lem:tree} to the $X$ readings in each complete
block with $B=4$, and telescope. The one-step upper mean errors
sum to $o(1)$ by \eqref{eq:envelope} with block length one.
The total expected travel is bounded by \eqref{eq:var}. Replace
$X$ by the ordinary short reading at the very first and very last
block endpoints. The extra integrated error is $O(1/l)$ by phase
averaging and the Lipschitz bound for $\phi_c$ on $[0,1]$. We get
\begin{equation}\label{eq:coarse}
 \limsup_{l\to\infty}\limsup_{n\to\infty}
       \E\big(\phi_c(d_{\rm last})-\phi_c(d_{\rm first})\big)\le0
                                  \quad(0\le c<1).
\end{equation}
Here $\E$ includes the choice of phase. More explicitly choose
$m$ large, then $\delta$ small enough to make $2^m\delta$ small.
For that $\delta$ choose $\tau$ small, then $l$ large, before
letting the physical scales tend to infinity. This order permits
the use of the qualitative arithmetic bounds.

\subsection{Identifying the limiting short readings}

On compact interior windows of the parameter orthant put
\[
  d^{(j)}(z)=2^j\cD(\ang z,|\ang z|+2^{-j}).
\]
We may use simplices with top slightly above one in defining
\eqref{eq:mac}. By \eqref{eq:levels},
$\sum_j\|d^{(j+1)}-d^{(j)}\|_{L^1(J)}<\infty$.
Indeed pass to the limit first on any finite string of scales
starting at a sufficiently fine fixed scale. Thus $d^{(j)}$
tends to a function $d_*$ both almost everywhere and in local
$L^1$. We show
\begin{equation}\label{eq:unit}
                    d_*=1\quad\text{a.e. on }\{f>0\}.
\end{equation}

For fixed $l$ take $L_0=n2^{-j}$, $j$ large and fixed.
Choose $L_N$ in
$[2^{-l}\xi R_n,2^{1-l}\xi R_n)$ where the small constant
$\xi>0$ depends only on the two directions. The last complete
endpoint has physical side $L$ between $2^{-l}\xi R_n$ and
$\xi R_n$ in plane parameters. Replace each marked site by
density one on its parameter cube $(u+[0,1)^d)/n$. This gives the
same weak limit. For a point of such a cube the primitive
coordinates are above those of the site by bounded nonnegative
amounts in bit units. On its slice take the square containing
the point at the last endpoint. The diagonally next square has
corner at the upper corner of this square. The primitive
coordinates there still dominate those of the site and their
total increase is at most $H_0 L+O(1)$.

A word from the dictionary, followed by multiplication by the
relative integer multiplier, now specifies the next corner's
$L$ bits with bounded ambiguity. We choose $(H_0+1)\xi<1$.
The list index and the extra description have length $o(R_n)$.
The relative exponents, word lengths and $R_n$ cost
$O(\log(2+R_n))$ bits. Since $l$ is fixed, the short reading
on the next square is $1-o(1)$ uniformly. Translation to the
diagonally next square is injective and area preserving. To
stay in the domain of integration we may first shrink $J$ by
any small fixed amount, then let that amount tend to zero.
This proves
\[
       (1-c)^2\int_J f
            \le \liminf_{n\to\infty}\E\phi_c(d_{\rm last}) .
\]

At the first endpoint, for each fixed initial phase $i<l$,
translation averaging and \eqref{eq:mac} give, as $n\to\infty$,
the integral of $\phi_c(d^{(j+i)})$ on $J$ up to $O_J(2^{-j})$
from the enlarged boundary. The error in the upper estimate
leading to \eqref{eq:coarse} is uniform for fixed large $j$.
We can thus first pass to the limit in $n$, then let $j\to\infty$
for fixed block length, and use \eqref{eq:coarse} to conclude
\[
                 (1-c)^2\int_J f\le \int_J\phi_c(d_*).
\]
The constant Jacobian of the chosen parameter basis is understood
on both sides. Use a countable basis of rectangles and rational
$0<c<1$. At any common density point with $d_*<1$, one can
choose $d_*<c<1$, which forces $f=0$. This proves \eqref{eq:unit}.

\subsection{The last grid is in the primitive coordinates}

Take $h=2^{-j}$ and choose a fixed power of two $M>k+1$.
At almost every point in $\{f>0\}$ the simplex at $\ang z$ of
length $Mh$ has deficit $(1-o(1))Mh$. By rounding every coordinate
up to the $h$-grid it contains a simplex of length $h$ on that grid.
By \eqref{eq:lip} this smaller simplex also has deficit $(1-o(1))h$.
Choose $\eps_j\downarrow0$ slowly enough that, outside parameter
volume tending to zero, the rounded simplices have deficit at
least $(1-\eps_j)h$. Omit those crossing the top of $\Delta_0$.
The discarded strip has vanishing parameter volume.

Apply Lemma~\ref{lem:select} on the primitive grid to the distinct
rounded simplices so obtained. By Lemma~\ref{lem:glue} each
enclosing simplex of a tight block has deficit at least $1-\eps_j$
times its length. Their total length is at most one. Every point
accounted for lies, in primitive coordinates, within $O(h)$ of
some such hull of length at least $h$. Even with this enlargement
the inverse image of a hull of length $l'$ in the parameter window
has volume $O((l')^2)$. The tail estimate and compactness argument
of Lemma~\ref{lem:compact} therefore apply. The limiting positive
length hulls cover the required set, are admissible and are full
by continuity. Another use of \eqref{eq:glue} proves the last
assertion of Theorem~\ref{th:cover}.

\section{Singular mass and positive local dimension}\label{sec:upper}

\subsection{From weak limits to one dictionary}

Let $\Lambda_n(x_n)\to\lambda$. Normalize the circle marginal to
a probability $\mu$. Its Lebesgue decomposition is invariant
term by term since each multiplication preserves $\haar$ and maps
null sets to null sets. The absolutely continuous part is a multiple
of $\haar$, by the Riemann--Lebesgue lemma applied at frequencies
$k b_1^j$ for fixed nonzero $k$. Choose a Borel null set $F$
carrying the singular part and closed under forward and inverse
images by the generators. This is done by countably many
applications of these operations.

On restricting $\lambda$ to any Borel set of positions and to
$F^c$ in the circle, its circle projection is invariant and
absolutely continuous. It is therefore a multiple of $\haar$.
By disintegration, using a countable determining set of tests,
\begin{equation}\label{eq:conditional}
       \nu_z=(1-\alpha(z))\haar+\nu_z|_F,\qquad
             \alpha(z)=\nu_z(F),\qquad E_\lambda=\{\alpha>0\}
\end{equation}
almost everywhere in $W$. In particular singular masses can be
integrated over positions in this setting.

Suppose the singular part is nonzero and normalize it to $\nu$.
Its entropy for multiplication by any one generator is zero
by the joint ergodic decomposition and the positive entropy
theorem of Rudolph and Johnson \cite{Rudolph,Johnson}. Indeed,
almost every component is carried by $F$ and the semigroup is
nonlacunary. To see the latter, take two generators with irrational
logarithm ratio. A sufficiently long fixed initial segment of multiples
of one logarithm is an arbitrarily fine net modulo the other. Adding
nonnegative multiples of the other then gives the same accuracy at
all sufficiently large heights. For clarity, for any fixed generator let $H_j$
denote entropy of its first $j$ digits. Group the ergodic
components into finitely many classes according to their distributions
of the first $j$ digits, so that entropy of the mean distribution
in each class exceeds the average of the entropies by at most
one bit. This is possible by continuity on a finite simplex.
For the class weights $p_i$ and averaged laws $\nu_i$,
\[
 H_{lj}(\nu)\le H(p)+\sum_i p_i H_{lj}(\nu_i)
                    \le H(p)+l\sum_i p_i H_j(\nu_i).
\]
Divide by $lj$, let $l\to\infty$, then $j\to\infty$, using dominated
convergence for the component rates. This proves the assertion.
Mixing $\nu$ with $\haar$ changes the weighted sum of block
entropies by at most one bit. Since the digit partition generates,
this proves the entropy identity in Section~\ref{sec:first}.

The entropy of the partition into $2^R$ equal dyadic arcs under
$\nu$ is $o(R)$, by taking enough digits in base $b_1$ that each
cell meets at most two dyadic arcs. The cells of mass at least
$2^{-\epsilon_R R}$ carry mass $1-o(1)$ for a sufficiently slowly
decreasing $\epsilon_R\to0$, by Markov's inequality for the
information content. Enlarge each such cell by a cell length
on either side and use open arcs. Their number is $2^{o(R)}$.

For fixed $R$ and a continuous nonnegative position test, the
lower weak limit of the integral over the marked sites in these
arcs dominates the integral against $\alpha(z)\dd z$ up to
$o_R(1)$ times the uniform norm. This follows by lower
semicontinuity and \eqref{eq:conditional}. Choose $R_n\to\infty$
so slowly that this conclusion holds in the limit for a countable
dense set of tests, and $2^{R_n}=o(n)$. The whole dictionary can
be encoded in $o(n)$ bits. Append it to the existing oracle with
a self-delimiting length. This leaves \eqref{eq:mac} unchanged.
After extraction the marked positions converge to $f(z)\dd z$
with $1\ge f\ge\alpha$ on $W$. Theorem~\ref{th:cover} now supplies
an admissible full cover of $E_\lambda$. If the singular part is
zero, the empty cover suffices.

\subsection{A flat interval of description lengths}

For any such full simplex of length $h=t-|a|$, apply
\eqref{eq:glue} to it and the initial simplex of length $|a|$
at zero, omitting the latter if $|a|=0$. They satisfy
\eqref{eq:pack}. Put
\[
              k(v)=v-\cD(0,v)
                  =\lim_n \frac{K_{nv}^{A_n}(x_n)}{n}.
\]
By \eqref{eq:lip} this is nondecreasing and 1-Lipschitz. Gluing
gives $k(t)\le k(|a|)$, so $k$ is constant on $[|a|,t]$.
Consequently if for some fixed $A$ the rate $K_l^A(x)/l$
tends to a positive limit, every joint limit in every window
must be $\Ind_W(z)\dd z\,\haar(\dd y)$. Otherwise extraction along
a bad sequence would give a nontrivial flat interval for a linear
function of positive slope. The same conclusion holds if every
macroscopic increment of the description lengths has positive
lower rate, meaning that for all $0\le u<v$,
\[
            \liminf_{n\to\infty}
            \frac{K_{nv}^A(x)-K_{nu}^A(x)}n>0 .
\]

\begin{proof}[Proof of Theorem~\ref{th:exact}]
Choose one oracle encoding the masses of all dyadic cells under
$\sigma$ to arbitrary precision. If $I_l(x)$ denotes the level $l$
cell of $x$, then for $\sigma$-almost every $x$,
\[
          K_l^A(x)=-\log\sigma(I_l(x))+O(\log(2+l))
                    \quad(l\in\N).
\]
For the lower bound, sum the masses of cells with description
length less than their information minus $2\log l$.
The sum is at most $l^{-2}$ by the prefix inequality.
Also almost surely the cell information is at most $2l$ for
all large $l$ by counting cells. For the upper bound give $l$
and an integer $j$ just above the information, then give the
index among cells of mass strictly greater than $2^{-j}$, an
enumerable list of size at most $2^j$.
A cell with a neighbor more than $l^2$ times as heavy belongs
to a collection of total mass at most $2/l^2$.
Borel--Cantelli now identifies the rate of the cell information
with the local dimension wherever the latter exists, almost
surely. The preceding pointwise implication gives all windows and
systems on this same set of points.
\end{proof}

\section{The information available between deadlines}\label{sec:stop}

\subsection{Putting the intervals as late as possible}

Consider a finite family of full simplices supplied by the
covering principle, ordered by nondecreasing $t_i$, with ties
broken arbitrarily. Write $H_i=h_1+\cdots+h_i$, $H_0=0$, and set
\begin{equation}\label{eq:right}
       u_i=H_{i-1}+\min_{j\ge i}(t_j-H_j),\qquad v_i=u_i+h_i .
\end{equation}
Then $0\le u_1$, $v_{i-1}\le u_i$ and $v_i\le t_i$.
Equivalently, working backwards, $v_i=\min(t_i,u_{i+1})$ with
the final $v_i$ equal to the last deadline. It follows that the
length of $[0,t]$ off the stopped intervals $[u_i,v_i]$ is
$\RR(t)$ of \eqref{eq:clock}. To verify this directly, the
amount stopped up to $t$ is at least $H(w)-(w-t)$ for every
$w\ge t$. Equality holds for $w=t$ when $t$ lies in a gap
and by taking the right endpoint of the consecutive run of
touching intervals containing $t$ otherwise. Each such run
ends at its last original deadline.

We claim $k$ is constant on every $[u_i,v_i]$. Take $j$
attaining the minimum in \eqref{eq:right}. Add the initial
simplex of length $u_i$ to the family with indices $i,\ldots,j$,
unless $u_i=0$. For any nonempty subset of these indices
with last index $l$ we have
\[
            u_i+\sum_{p\ \mathrm{in\ the\ subset}}h_p
                    \le u_i+H_l-H_{i-1}\le t_l .
\]
Thus the enlarged family is admissible. Since
$u_i+H_j-H_{i-1}=t_j$, gluing at $t_j$ yields $k(t_j)=k(u_i)$.
The claim follows. In particular
\begin{equation}\label{eq:available}
    0\le k(t)-k(u)\le \RR(t)-\RR(u),\qquad 0\le u\le t\le1 .
\end{equation}
For a countable family the same inequality follows by exhaustion,
since the tail sum of the lengths bounds the uniform change in
$\RR$. This also proves the asserted regularity of $\RR$.

\subsection{The fastest allowed increase}

The function $\WW_r$ of \eqref{eq:rateclock} is the largest
function satisfying \eqref{eq:available} and lying below $rt$.
Indeed the upper bound follows by using any earlier $u$.
The formula itself gives the upper increment bound by restricting
the minimum to earlier times. Later candidate starting times
cannot decrease the value since $ru$ is increasing and
$\RR$ is nondecreasing. This proves the lower increment bound.
For a finite family and $v_0=0$, put $w_i=\WW_r(v_i)$.
Then $w_0=0$ and
\begin{equation}\label{eq:run}
                w_i=\min\{r u_i,\ w_{i-1}+u_i-v_{i-1}\}.
\end{equation}
On a gap the value is the smaller of the line of slope one
from the previous endpoint and the line $rt$. On a stopped
interval it is constant. Thus the lower bound $\WW_r(t)\ge st$
need only be checked at the endpoints $v_i$.

When $x_n=x$ and the original oracle is fixed, the inequalities
$\ubar^A(x)\ge s$ and $\obar^A(x)\le r$ imply $st\le k(t)\le rt$.
The preceding argument proves necessity in Theorem~\ref{th:rates}.
In particular every target of $x$ satisfies
\begin{equation}\label{eq:gamma}
             \Gamma(E_\lambda)\le 1-\ubar^A(x).
\end{equation}

\subsection{Making the inequalities strict}

We will need finite approximations with room to spare. Truncating
an admissible family only increases the available increments in
\eqref{eq:available}. To see this, inserting intervals into the
backward schedule may move other intervals to the left.
For a direct verification, after a single insertion of length $b$
and deadline $v$ the change in the minimum of $w-H(w)$ for
$w\ge t$ is as follows. For $t\ge v$ it decreases by $b$.
For $t<v$ it is the change from comparing the old infimum on
$[t,v)$ to the old minimum on $[v,1]$ lowered by $b$.
The decrease is nondecreasing in $t$. This proves the assertion,
including countable limits. The same argument applies to
shortening lengths while fixing deadlines.

For a finite family, move each corner forward by $\eps h_i/k$
in each of the $k$ primitive coordinates, keeping $t_i$ fixed.
Here $k$ in the denominator is the number of primitive bases.
All lengths become $(1-\eps)h_i$. For every nonempty $J$
the increase of $g_J$ is at most $\eps\max_{i\in J}h_i$.
Thus \eqref{eq:pack} becomes strict for $|J|\ge2$ and
$H_J<T_J$ for all nonempty $J$. Denote the new functions by
$\RR',\WW'_r$. We also have
\[
                   \RR'(t)\ge (1-\eps)\RR(t)+\eps t .
\]
Suppose \eqref{eq:feasible} holds and $s<1$.
If $r=1$ then $\WW'_1=\RR'$ gives a uniform strictly better
lower rate. If $r<1$ use any $r'>r$ up to one. Then
$\WW'_{r'}(t)>st$ for every $t>0$. In the defining minimum,
$u>0$ gains $(r'-r)u$, and $u=0$ uses the last display.
Near zero the new function is $r't$. Hence a bound
$\WW'_{r'}(t)\ge s't$ with some $s'>s$ holds on the whole
interval. We may take both changes of rates arbitrarily small.

\section{Interpolation on several simplices}\label{sec:target}

\subsection{A lattice with exponentially small covering radius}

Fix a finite admissible family with the two strict inequalities
from the previous subsection. Let $H$ be its total length,
$T$ its highest top, and $m$ its cardinality. Take
\[
 Q_i=\prod_j c_j^{\lfloor n a_{ij}/\log c_j\rfloor},
 \qquad
 U_n=\{x:\|Q_i x-\theta_{i,n}\|_{\T}<2^{-nh_i}\ \text{for all }i\},
 \qquad
 \dd\mu_n=2^{nH}\Ind_{U_n}\dd x .
\]
There is no restriction on the offsets $\theta_{i,n}$.

\begin{lemma}\label{lem:mesh}
For some $\beta>0$ depending only on the fixed family and bases,
\begin{equation}\label{eq:large}
           \mu_n(B(x,r))\asymp r\qquad (2^{-n\beta}\le r\le1)
\end{equation}
uniformly for all $x$ and all large $n$. At every $0\le v\le1$,
\begin{equation}\label{eq:small}
            \mu_n(B(x,2^{-nv}))\le2^{-n\RR(v)+o(n)}
\end{equation}
uniformly. The empty family gives Lebesgue measure.
\end{lemma}

\begin{proof}
The second estimate follows from \eqref{eq:words} at final time
one, multiplying by $2^{nH}$ times the length of a binary cell at
precision $\lfloor n\rfloor$. We prove the first estimate for a nonempty family.

Let $K_n$ be the symmetric body in \eqref{eq:lattice} with $v=0$
and zero errors, and use the lattice $\prod_i Q_i^{-1}\Z$.
At the full space the weight is $T-H$ and there is a strict gap
to all other spaces by Lemma~\ref{lem:lattice}. Only finitely many
values of the weight are possible. Shrinking the real body by
$2^{-\sigma n}$ reduces the weight of each space by $\sigma$
times its dimension. Thus for a sufficiently small $\epsilon>0$,
the lattice point counts in $2^{-\epsilon n}K_n$ and
$2^{-2\epsilon n}K_n$ have exponents
\[
                           T-H-m\epsilon,\qquad T-H-2m\epsilon
\]
by Lemma~\ref{lem:count}. The points in the larger of these two
bodies span $\R^m$ for all large $n$. Otherwise, in their span
take a maximal subset separated by more than $2^{-2\epsilon n}$
in the norm with unit ball $K_n$. Volume comparison bounds its
cardinality by $(1+2^{1+\epsilon n})^{m-1}$. Subtracting a nearest
member puts the remaining differences into the smaller body.
This contradicts the ratio of the two counts.

Choose $m$ independent vectors in the larger body. They generate a
sublattice with a fundamental parallelepiped of diameter at most
$m2^{-\epsilon n}$ in this norm. We may count in its translates,
then sum over the cosets to recover the full lattice density
$\prod Q_i$. This argument is unchanged by an arbitrary common
translation of the lattice in $\R^m$.

Take $i_*$ of maximal $t_i$. In the affine lattice
$z_i=(j_i+\theta_{i,n})/Q_i$ count points in
\[
        |z_{i_*}-x|<r/2,\qquad
        |z_i-z_{i_*}|<c_0\,2^{-nt_i}\quad (i\ne i_*).
\]
For $r\ge2^{-\beta n}$ with $\beta$ sufficiently small, each
face tolerance dominates the corresponding displacement in a
fundamental parallelepiped by a factor tending to infinity.
Indeed the difference constraint in $K_n$ has scale $2^{-nt_i}$
for this pair. Enlarge and shrink the box by these displacements.
For each coset the volumes give matching bounds after division
by the cell volume. The resulting count for the affine lattice is
\[
             \asymp r\,2^{-n\sum_{i\ne i_*}t_i}\prod_i Q_i
             \asymp r\,2^{n(T-H)}.
\]
Here and below use a periodic lift to the line if a ball crosses
zero. Choose $c_0$ sufficiently small. Each such tuple supplies
an interval of hits of length $\gg 2^{-nT}$ in the ball, since the
actual tolerances $2^{-nh_i}/Q_i$ are comparable to $2^{-nt_i}$.
Different tuples have disjoint hit intervals as all $h_i>0$.
Every hit in the ball is counted by enlarging the constants,
and each tuple then supplies length $O(2^{-nT})$. This proves
\eqref{eq:large}.
\end{proof}

\subsection{Excluding further singular mass}

Take an arbitrary sample sequence $x_n$ for which the joint
empirical law converges to $\lambda$. Put
$\theta_{i,n}=Q_i x_n\bmod1$. Let $C$ be the preimage under
$\ang$ of the union of the chosen simplices, intersected with $W$.
Define
\begin{equation}\label{eq:paste}
       \lambda_C=\lambda|_{C\times\T}+
                \Ind_{W\setminus C}(z)\dd z\,\haar(\dd y).
\end{equation}

\begin{lemma}\label{lem:paste}
For every weak neighborhood of $\lambda_C$, for some $\eta>0$
and all large $n$, every point of $U_n$ outside a set of $\mu_n$
measure $O(2^{-\eta n})$ has joint empirical law in that neighborhood.
One may use different sample sequences with convergent joint laws
on different simplices, along the same scales, taking the indicated
restrictions in \eqref{eq:paste}.
\end{lemma}

\begin{proof}
Inside simplex $i$ the primitive multiplier at an observed site
is divisible by $Q_i$, by the downward rounding of the corner
exponents. Off a strip of height $\eps$ next to the top, replacing
the sample by a hit changes the orbit value in circle distance by
$O(2^{-\eps n})$. The inverse images of the boundaries have measure
zero. This gives the assertion on $C$ uniformly, also with separate
samples.

For the complement use an oracle $B_n$ giving each offset to
$\lceil nh_i\rceil+2$ bits and the rounded lengths. We need no
upper bound on the size of this oracle. For a fixed oracle at
level $n$, the $x$ with
\begin{equation}\label{eq:bad}
               K_n^{B_n}(x)<n(1-H-\eta)
\end{equation}
occupy $\mu_n$ mass $O(2^{-\eta n})$ by counting binary words.
If the assertion failed we could take $\eta\to0$, a subsequence,
and hits failing the neighborhood test but avoiding \eqref{eq:bad}.
Pass to limits of their laws and of their scaled deficits relative
to $B_n$. The full initial simplex has deficit at most $H$.
Each selected simplex is full, since its corner word takes only
$O(\log(2+n))$ bits given the offset. The dictionary used in
Section~\ref{sec:upper} can be added at cost $o(n)$, preserving
both facts.

If any non-Haar region of positive measure remains outside $C$,
the covering principle gives another full simplex with an interior
point outside the finite closed union in primitive space. Place
a sufficiently small positive length simplex about that point
inside the full simplex and outside the union. It too is full.
Adding it preserves \eqref{eq:pack}. For two or more old members
use the finitely many strict gaps, and for just one old member the
point outside it strictly increases its enclosing length. We can
choose the new length smaller than all these increases.
Now \eqref{eq:glue} forces the initial deficit to exceed $H$,
a contradiction. Thus the limiting law is \eqref{eq:paste}, which
proves the lemma. In the empty case exactly the same argument
excludes any extra full simplex.
\end{proof}

The two oracle uses have different roles. To deduce a bound on the
original starting point we append only $o(n)$ bits. For the
interpolation lemma the offsets may require a linear number of
bits, but the short descriptions are counted relative to one
fixed list at each scale.

\section{A tree of prefixes with prescribed information}\label{sec:regular}

Here we pass from the interpolating measures to actual binary
choices, retaining control of description lengths at intermediate
times. This step also handles a sampling sequence growing
arbitrarily fast.

Fix one attainable target and one required weak accuracy.
Use the cover in \eqref{eq:feasible} and the finite approximation
of Section~\ref{sec:stop}. The part of $E_\lambda$ lost by
truncating the family has arbitrarily small volume. The additional
loss on shrinking finitely many simplices tends to zero because
their boundary preimages are null. Thus the law \eqref{eq:paste}
is as close to $\lambda$ as required. Work along the sequence
witnessing attainability. All subsequent $R=\RR$ and $W_*=\WW_{r'}$
in this section refer to this strict finite family.

\subsection{Many extendible prefixes in every early cell}

Let $G_n\subset U_n$ be the points giving the desired approximation,
with a small reserve in the accuracy. Lemma~\ref{lem:paste} gives
$\mu_n(U_n\setminus G_n)\ll 2^{-\eta n}$. Choose $v_0>0$
smaller than $\eta$, the $\beta$ in Lemma~\ref{lem:mesh},
and the first stopped time. If there are no stops, only the
first two restrictions are needed. Then
\[
        R(t)=t,\quad W_*(t)=r't\quad(0\le t\le v_0)
\]
and \emph{every} level $\lfloor nv_0\rfloor$ cell has
$\mu_n$ mass in $G_n$ comparable to $2^{-nv_0}$.
The positive constant $v_0$ can be different at every stage.

Take a fixed finite grid $v_0<v_1<\cdots<v_m=1$.
Use level $v_j$ to mean binary length $\lfloor nv_j\rfloor$.
In a level $v_j$ cell having at least $2^{-nR(v_j)-o(n)}$
mass in $G_n$, there are at least
\begin{equation}\label{eq:children}
         2^{n(R(v_{j+1})-R(v_j))-o(n)}
\end{equation}
children at the next grid level, each having at least
$2^{-nR(v_{j+1})-o(n)}$ mass in $G_n$.
Indeed \eqref{eq:branch} bounds the number of children with
positive mass. Discard the children having less than the parent
mass divided by twice this upper bound. Half the mass remains.
The individual upper estimate \eqref{eq:small} gives
\eqref{eq:children}. All errors can be chosen uniformly over
the cells by finite induction. The count \eqref{eq:branch} inside each parent is essential here.

For a fixed $\delta>0$, retain at each step precisely $2^{l_j}$
children per retained parent, where
\begin{equation}\label{eq:freebits}
        l_j=\left\lfloor n
              \big(W_*(v_{j+1})-W_*(v_j)-\delta\big)_+
                                                \right\rfloor .
\end{equation}
The bound on increments by $R$ shows this is possible for large $n$.
For $l_j=0$ one child suffices.

\subsection{Short descriptions of the choices}

We detail why no sample or target oracle will enter the final
upper bounds for ordinary complexity. On the set of possible joint
limits the position marginal is fixed. Finite weak tests may
be taken as products of rational piecewise linear functions
supported on compact subrectangles of the interior of the window
and trigonometric polynomials with rational real and imaginary
coefficients. Sums of such products determine the law, by
uniform approximation on compact subsets and the zero boundary
measure. The position marginals of the empirical laws converge
uniformly in the starting point, so the omitted position mass
can be made arbitrarily small. Choose rational target intervals
for the tests with room for the preceding approximations. Their
description length can depend on the stage. This does not require
a computable window or a computable target.

On the support of these tests $|\ang z|$ is bounded away from one.
The oscillation of every tested average on a cell at the final
binary level therefore tends uniformly to zero. Replacing the
scale by $N=\lfloor n\rfloor$ in the normalization and in the
position tests also makes an $o(1)$ change uniformly, by uniform
continuity on bounded sets. The tests vanish outside the chosen
interior rectangles, so evaluation uses a finite sum over a known
box of indices. We can test strict inequalities at dyadic
midpoints by increasing precision.

Given any initial level $v_0$ word, search by dovetailing over
all finite branching tables with the prescribed lengths, level
sizes and child counts. Require the tested averages at all terminal
midpoints to pass the chosen strict comparisons. There is such
a table by the preceding construction and the reserved accuracy.
Take the first certified one in a fixed search order, with children
ordered lexicographically. Every point of every final cell then
gives the desired weak approximation, allowing the remaining
reserve. In particular nothing on the selected table needs to
pass a complexity test. The earlier high-complexity argument
was used solely to prove existence.

The stage data for this search, including integer levels and child
counts, cost $O_{\rm stage}(1+\log N)$ bits. This is $o(Nv_0)$
as $N$ tends to infinity at the fixed stage. At each grid level
the word can therefore be described by the earlier word, this
overhead and the binary child indices used so far.

\section{Realization and critical measure}\label{sec:realize}

We finish Theorem~\ref{th:rates}. In each system choose a countable
dense set of the required targets. Closedness of the set of
accumulation points of a sequence of measures on a compact space
allows this reduction. Cycle through these countably many requests
with accuracies tending to zero and with sampling scales chosen
successively later. An empty list of requests can be replaced by
the requirement of attaining the Haar profile in one fixed system.

Suppose first that $s<1$. At stage $i$ choose a strict approximation
as above with upper rate $r_i\to r$, $r_i\ge r$ and lower allowance
$s_i>s$ tending to $s$. We may take $r_i$ rational, with $r_i=1$
if $r=1$. Take $s_i<r_i$ and write $\Delta_i=s_i-s>0$.
The grid and $\delta$ of Section~\ref{sec:regular} can be chosen with
\begin{equation}\label{eq:finegrid}
     \max_j(v_{j+1}-v_j)+(m+1)\delta
                       < v_0\,\min(\Delta_i/16,1/i).
\end{equation}
The grid starts at $v_0$, not at zero. Choose the sample
scale at this stage sufficiently large after all these parameters
have been fixed.

\subsection{Before the first grid level}

Let $L$ be the end of the preceding stage.
Up to $\lfloor nv_0\rfloor$, add unrestricted digits at the
positions where $\lfloor r_i j\rfloor$ increases, indexing new
positions by $j=1,2,\ldots$. Use zeros at all other positions.
At any intermediate length the rule only needs $L$, $r_i$ and
the current length. In particular one does not encode the very
large future $N$ at a short prefix. This is allowed since
\emph{every} word at level $v_0$ admits the construction.
Take $L/(nv_0)$ arbitrarily small compared with $\Delta_i$ and
$1/i$. The total number of free bits at that level divided by
its length then differs from $r_i$ by as little as desired.
We can predetermine the rational upper rates, so the preceding
stage can pay for the finite description of the next one.

\subsection{On and after the grid}

Use the table described in Section~\ref{sec:regular}.
At its grid levels the cumulative number of free bits, including
the child indices, differs from $nW_*(v_j)$ by at most
\[
                       L+O(m+1)+n m\delta .
\]
Between consecutive levels, use the completed count at the left
endpoint for a lower estimate and the count at the right endpoint
for an upper estimate. Their difference is at most the grid gap
times $n$ plus two. By \eqref{eq:finegrid}, throughout the grid
the lower count is at least $(s+\Delta_i/2)$ times the current
length, and the upper count is at most $(r_i+o(1))$ times
that length, for sufficiently large $n$.
At the end append zeros until the ratio of the cumulative
free bits to the current length is within one rounding step of
$s+\Delta_i/4$. These extra digits do not affect any of the
earlier whole-cell tests. This sets the liminf even if the
information allowed by a target greatly exceeds the desired rate.

Let $M_l$ be the number of free bits completely read at length $l$,
counting a table index only when its entire level is reached.
Inside the initial segment before the first stage we may fix any
finite binary word. We have constructed the choices so that
\begin{equation}\label{eq:construct}
 \liminf_l M_l/l=s,\qquad \limsup_l M_l/l=r,\qquad M_l-sl\longrightarrow+\infty .
\end{equation}
For the last assertion, during the initial part of a stage the
excess is bounded below by the preceding final excess minus one.
On the grid and during the zero extension it suffices to take
$\Delta_i n v_0\to\infty$. This argument includes $s=r=0$.

\subsection{Rates and dimensions of the resulting set}

Every retained word of length $l$ has complexity at most $M_l+o(l)$.
Between grid levels encode through the next level, then truncate.
The cost of doing so is $o(l)$ by \eqref{eq:finegrid}.
For precision about the other overheads, encode all completed
stage parameters in self-delimiting form, with raw free bits
whose lengths are specified by those parameters. At stage $i$
take the finite earlier parameter lengths plus the search data
to be at most $nv_0/i$, possible since the latter data cost
$O_i(1+\log n)$. The zero extension requires just its length.
Before level $v_0$ the only new data needed are the initial rule
and the current length. The old parameters at the previous
stage end have relative cost tending to zero. This proves the
claimed uniform bound even along arbitrarily sparse sampling
sequences.

Take all binary choices and child indices independently and
uniformly. A dyadic cell of level $l$ has probability at most
$2^{-M_l}$ since it fixes all completed indices. The law is
nonatomic by \eqref{eq:construct}, so there is no binary boundary
problem. Counting short descriptions and using Borel--Cantelli
shows that almost surely $K_l(x)\ge M_l-O(\log l)$ eventually.
Both rates are therefore as prescribed. The uniform ball estimate
$o(\rho^s)$ from \eqref{eq:construct} implies infinite critical
measure on any full-measure subset. Start the construction in a cylinder inside any given open interval
and take a countable union of the resulting sets over a basis of
intervals.

Along lengths where $M_l/l\to r$, every subset of positive outer
probability needs at least a constant times $2^{M_l}$ dyadic
cells. The countable upper box characterization of packing
dimension gives the lower bound $r$ on the full-measure set.
For the opposite bounds use the following elementary facts,
valid also with a fixed oracle. The set $\{\ubar^A\le s\}$ has
Hausdorff dimension at most $s$, by covering at infinitely many
lengths with at most $2^{(s+\eps)l+1}$ cells at length $l$.
The set $\{\obar^A\le r\}$ has packing dimension at most $r$,
by using the corresponding eventual estimate and taking a
countable union over starting lengths. These are the elementary
directions of the point-to-set arguments of Lutz and Lutz
\cite{LL}.

If $s=1$ then $r=1$ and every required profile is Haar by
\eqref{eq:feasible}. Almost every point for Lebesgue measure has
rate one by counting and satisfies Theorem~\ref{th:exact}.
This completes Theorem~\ref{th:rates}.
For Theorem~\ref{th:prescribed}, let $\gamma$ be the indicated
supremum. Use Lemma~\ref{lem:compact} and the rates $1-\gamma,1$
for the lower bounds. For the upper bound apply
\eqref{eq:gamma} to every target of a single point and use the
short-description covering just given.

\section{Maximizing singular mass}\label{sec:max}

\subsection{A geometric formula for general windows}

For a bounded nonnegative Riemann integrable weight $w$ on $W$
with positive integral, normalize $w(z)\dd z$ to a probability
$\omega$. Use the corresponding weighted empirical probabilities
on the circle. Fix $0\le s\le r\le1$.
The largest possible singular mass of any of their limits subject to
$\ubar\ge s,\ \obar\le r$ is
\begin{equation}\label{eq:generalopt}
 \sup_{\cov}
   \omega\left(\left\{z:\ang z\in\bigcup\cov\right\}\right),
 \quad \cov\text{ admissible},\quad \WW_r(t)\ge st .
\end{equation}
The same value applies to the mass of any prescribed finite
orbit $O$ as above. In the upper bound one can use rates with
any fixed oracle.

Indeed a subsequence giving a circle limit can be refined to one
giving a joint limit. The weighted projection is then the
integral of the conditional laws against $\omega$, since the
discontinuities are null for the position marginal.
Use \eqref{eq:conditional} and Theorem~\ref{th:rates}.
For the converse, the supremum can be taken over finite families
and can also be achieved by a countable family. Truncation only
increases available increments. For attainment take a sequence
of near maximizers and pass to a limit as in
Lemma~\ref{lem:compact}. On any finite set of surviving entries
the stopped intervals from \eqref{eq:right} converge after sorting
the tops along a subsequence, even when there are ties in the
limit. Their available functions converge uniformly. This proves
feasibility on every finite subset and hence on the limit family.

For a maximizing family, prescribe the uniform law on $O$ on its
preimage and $\haar$ elsewhere. This profile is attainable.
For each finite strict approximation take the sample constantly
equal to a point of $O$. Its joint law is the product with the
uniform orbit probability, by invariance of the conditional laws
and transitivity on the finite set. Lemma~\ref{lem:paste} supplies
the pasted laws, and taking successively later scales with growing
finite families and vanishing shrinkage supplies the claimed
profile. Theorem~\ref{th:rates} gives the simultaneous attainment,
dimension and local assertions in Theorem~\ref{th:trade}, once
\eqref{eq:box} has been established. Different orbits can be
required along different subsequences. There are only countably
many such finite orbits.

For instance in the full simplex of $d$ coprime generators, at
$r=1$ the total singular proportion is at most
$\sum h_i^d\le(1-s)^d$, and a single simplex of length $1-s$
at top one attains it. This proves the comparison in
Section~\ref{sec:first}, using the level argument below.
The first $M$ products in increasing order are exactly simplex
cutoffs since the multipliers are distinct.

\subsection{Rectangles and the two rates}

We now use pairwise coprime generators as the primitive bases.
In the height coordinates the box has side lengths $p_i$ summing
to one. A simplex of top $t$ and length $h$, with corner inside
the box, leaves side lengths $l_i$ above its corner with sum
$1-t+h$. The fraction it cuts out is at most $V_p(h,1-t)$.
To prove this, for two sides of fixed sum the section of their
rectangle at any fixed sum $x$ of the two coordinates has length
in the first coordinate
\[
                    \max(0,\min(x,l_i,l_j,l_i+l_j-x)).
\]
It cannot decrease when length is transferred from a longer
side to a shorter one up to equality or the latter's upper
bound. Integrate and, among maximizers, minimize the sum of
squares of the lengths. This gives $l_i=\min(p_i,L)$ as asserted.
The corner achieving these lengths has coordinates $p_i-l_i$.

The function $V_p(h,z)$ is nondecreasing in $z$ for fixed $h$,
and strictly increasing in $h$ for fixed $z$ on its allowed
interval. Indeed the optimal side lengths increase coordinatewise
when their sum increases. If $z>0$ and $h$ increases from a
positive value, the old rectangle already has positive volume
in a strip just above the old height. When $z=0$ one uses
the strict increase of the product of the sides. At $h=0$ the
claim is immediate. We will use also
\begin{equation}\label{eq:volume}
      0\le V_p(h,z)\le h^d/(d!P),\qquad
      |V_p(h',z)-V_p(h,z)|\ll_p |h'-h|.
\end{equation}
The latter follows by separately bounding the changed rectangular
strips and the changed height strip.

For any finite admissible family satisfying \eqref{eq:feasible}
retain just those members meeting the box in positive volume.
Put the intervals as late as possible using \eqref{eq:right}.
This can only increase the sum of the individual optimal volumes,
as $v_i\le t_i$. Put $a=1-s$, $b=1-s/r$ for $r>0$ as before.
For $a>0$ and $r>0$ the following change of endpoints will give both length constraints.
\begin{equation}\label{eq:paid}
       \tau_i=\frac{v_i-w_i}{a},\quad w_i=\WW_r(v_i),\quad \tau_0=0 .
\end{equation}
Then
\begin{equation}\label{eq:both}
 \tau_i\le v_i,\qquad
 h_i\le a(\tau_i-\tau_{i-1}),\qquad h_i\le b\tau_i .
\end{equation}
The first two assertions follow from $w_i\ge s v_i$ and
\eqref{eq:run}. For the last one, $s v_i\le r(v_i-h_i)$
gives $h_i\le b v_i$. Hence
\[
 b(v_i-w_i)\ge b((1-r)v_i+r h_i)
               \ge (1-r+rb)h_i=a h_i .
\]
For $s=r=0$ take $\tau_i=v_i$, and for $s=r>0$ no positive
interval is possible. Replacing the tops by $\tau_i$, extending
the partition to one and increasing each length to its allowed
maximum gives the upper bound \eqref{eq:box}. Truncation proves
the same for countable families.

Conversely take any partition and use the lengths of
\eqref{eq:box}, omitting zeros. Place each corner optimally.
Since $t_i-h_i\ge t_{i-1}$ the height intervals are disjoint
up to endpoints. For each subset the sum of lengths is at most
its highest top minus its lowest starting height, which proves
\eqref{eq:pack}. Its schedule is already in the form
\eqref{eq:right}. If $w_{i-1}\ge s t_{i-1}$ then
\[
 \min\{r(t_i-h_i),w_{i-1}+t_i-h_i-t_{i-1}\}\ge s t_i
\]
by the two length constraints. Thus \eqref{eq:feasible} holds
by induction, giving equality in \eqref{eq:box}.

\subsection{From points to sets}

The supremum \eqref{eq:box} is continuous in $(s,r)$ away from
$(0,0)$. To see this, omit from the sum all terms with
$t_i-t_{i-1}<\epsilon$, keeping the endpoints for all other
terms. The error is $O_p(\epsilon^{d-1})$ by \eqref{eq:volume}.
At most $1/\epsilon$ terms remain, with a uniform modulus of
continuity on compact parameter sets by the same estimate.
The function is nonincreasing in $s$ and nondecreasing in $r$
in their allowed ranges.

Let $s=\di E,\ r=\dpak E$ for the set of Theorem~\ref{th:trade}.
Use one oracle $A$ making $\obar^A(x)\le r$ on all of $E$.
Indeed for each rational $r'>r$ take a countable cover by sets
of upper box dimension less than $r'$ and supply, for each set at
each level, the list of dyadic cells meeting it. A point in that
set needs at most $r'l+O(\log l)$ bits eventually, with constants
allowed to depend on the chosen set. On the other hand
$\sup_E\ubar^A\ge s$ by the covering argument of
Section~\ref{sec:realize}. Take points with lower rate at least
$s-\eps$ when $s>0$ and apply the pointwise upper bound. The
case $s=0$ is trivial. This completes Theorem~\ref{th:trade}.

For $r=1$ the value increases strictly in $a=1-s$. In fact in
any sequence of near-optimal partitions with positive limiting
reward there is a term with $t_i-t_{i-1}$ bounded away from zero
by \eqref{eq:volume}. For a fixed increase of $a$ this term gains
a uniformly positive amount by continuity and strict increase
on a compact set. At the endpoints the single interval suffices
to see the values zero and one. Hence for $0<v<1$ the unique
$s$ with $\mx_p(s,1)=v$ gives the dimension of both the superlevel
and the exact level in Theorem~\ref{th:square}, for any such box.
Indeed a point on the superlevel must have $\ubar\le s$.
The simultaneous attainment at rates $s,1$ gives all the lower
and endpoint measure assertions there. It remains to compute the function explicitly.

\section{An explicit computation for two generators}\label{sec:two}

Write $0<p\le1/2$ for the short side and work with actual areas,
multiplying the normalized value by $p(1-p)$. Write $V$ for the
unnormalized single area. We assume $0<b\le a\le1$, the answer
being zero for $b=0$. Introduce
\begin{align}
 q&=1-b/a,\qquad t_c=\max\{1/(1+b),1-p\},\qquad m=m(a),\\
 f(x)&=\frac{x^2-(x-p)_+^2}{2},\qquad
 B(t)=\sum_{j\ge0} f(bq^j t) .                        \label{eq:past}
\end{align}
The term with $j=0$ uses $q^0=1$, including when $q=0$.

\begin{theorem}\label{th:explicit}
For $t_c\le T\le1$ put $z=1-T$ and $x=bT+z$. Then
\begin{align}
      G(T)&=B(qT)+\frac{x^2-(x-2p)_+^2}{4}
                                     -\frac{2-m}{4}z^2, \label{eq:scalar}\\
      \mx_{(p,1-p)}(s,r)&=\frac1{p(1-p)}
                            \max_{t_c\le T\le1}G(T) .       \label{eq:oned}
\end{align}
The maximizer is unique. Only finitely many truncations in
$B(qT)$ can occur, and the remaining terms sum to a quadratic.
For equal heights set
\[
       L=\frac{b(a-b)^2}{2a-b},\qquad D=1+2b-b^2-m-2L .
\]
Then the maximizing $T$ is $(1+b-m)/D$ and
\begin{equation}\label{eq:equal}
          \mx_{(1/2,1/2)}(s,r)=m-1+\frac{(1+b-m)^2}{D}.
\end{equation}
At $r=1$ the normalized value for any short side $p$ equals
$F_p(1-s)$ of Theorem~\ref{th:square}.
\end{theorem}

\subsection{The area and its slope}

The area without upper bounds on the two residual side lengths,
with their sum fixed at $h+z$, is
\[
   V^0(h,z)=
   \begin{cases}
       h^2/2 & h\le z,\\
       (h+z)^2/4-z^2/2 & h\ge z .
   \end{cases}
\]
For $h+z\le2p$ we have $V=V^0$. Otherwise the optimal residual
sides are $p,h+z-p$, giving
\[
   V(h,z)=
   \begin{cases}
        ph-p^2/2 & z\ge p,\\
        p(h+z-p)-z^2/2 & z\le p .
   \end{cases}
\]
Equivalently, put $t=\min(h,\max(p,2p-z))$. Then
$V(h,z)=V^0(t,z)+p(h-t)$.
For fixed $z$ the slope in $h$ is the slope of $V^0$ capped at $p$.
In particular the area is convex in $h$, also across the transitions.

\subsection{The beginning and end of a partition}

For $t\le t_c$ and $h\le bt$ we have $h\le1-t$ or $1-t\ge p$.
Hence $V(h,1-t)=f(h)$. The best total area up to endpoint
$t\le t_c$ is $B(t)$. For an upper bound take the preceding
endpoint $u$. If $u\le qt$ then
$B(u)+f(bt)\le B(t)$. If $qt\le u\le t$, the function
\[
                         B(u)+f(a(t-u))
\]
is convex in $u$ and has value $B(t)$ at both endpoints.
This proves the bound by induction. It is approached by using
the endpoints $t,qt,q^2t,\ldots$ backwards, stopping after
finitely many and starting at zero.

At the other end, put $\rho=a-m$. Then
\[
             \rho+\rho^2=a(1-a),\qquad m-a^2=\rho^2 .
\]
For a step consuming time $l$ and leaving time $z$,
\begin{equation}\label{eq:quad}
        4V^0(al,z)\le m\big((z+l)^2-z^2\big).
\end{equation}
When $z\le al$ the difference is precisely $(z-\rho l)^2$.
For $z\ge al$ the left side stays constant and the right side
increases. Thus one gets the optimum $m(1-T)^2/4$ on the part
after $T\ge t_c$. Indeed $1-T\le p$ precludes any clipping and
$a(t-u)\le 1-T\le bT$ for $T\le u\le t\le1$. Telescope
\eqref{eq:quad} and use $z=\rho l$ at every step, followed
by a final step of length tending to zero. If $\rho=0$ one
step suffices.

\subsection{Joining the two parts}

Take the first partition endpoint $T\ge t_c$ and its predecessor
$u$, possibly zero. Since $q\le 1/(1+b)$ we have $qT\le t_c$.
For $u\le qT$ the sum up to $T$ is at most
$B(qT)+V(bT,1-T)$. For $qT\le u\le t_c$ it is at most
\[
                       B(u)+V(a(T-u),1-T).
\]
Again this expression is convex in $u$. The endpoint $qT$ gives
an upper bound of $G(T)$ including the subsequent steps.
The endpoint $t_c$ gives at most $G(t_c)$ upon including those
steps, by the terminal calculation starting at $t_c$.
We used $1-T\le\min(p,bT)$ in rewriting the value in
\eqref{eq:scalar}. Conversely join the backward geometric partition
ending at $qT$ to the step ending at $T$, then use the forward
geometric partition for the remaining time. This proves
\eqref{eq:oned}.

\subsection{Uniqueness and the closed forms}

The function $G$ is continuously differentiable. On each quadratic
piece, the second derivative of $B(qT)$ is at most
\[
            \frac{b^2q^2}{1-q^2}=L\le b(1-b)/2 .
\]
For the inequality use $2(a-b)^2\le(1-b)(2a-b)$, which follows
from $a-b\le1-b$ and $2(a-b)\le2a-b$. Hence
$G''\le L+(1-b)^2/2-1+m/2\le -b/2$.
The derivative at $t_c$ equals $B'(t_c)-m(1-t_c)/2$.
When $t_c=1/(1+b)$, $B'(t_c)=a^2 b t_c/(2a-b)$.
When $t_c=1-p$, we have $b t_c\ge p$, so
$B'(t_c)\ge bp/(1-q^2)=p a^2/(2a-b)$.
Both comparisons give a strictly positive derivative since
$2a^2/(2a-b)>a\ge m$. At one the derivative is
$qB'(q)-(1-b)\min(p,b/2)$.
Here $qB'(q)\le L$ and $qB'(q)\le p(a-b)$, the latter strict for
$0<q<1$ since some terms are below the cutoff. The derivative
is negative for $b<1$. For $a=b=1$ the maximizer is one.

When $p=1/2$ there is no clipping in \eqref{eq:scalar} and
$B(qT)=LT^2/2$. Expanding the quadratic gives \eqref{eq:equal}.
For $r=1$ we have $b=a$, $q=0$. Without the cutoff the
maximum occurs at $T=1/(1+\rho)$ and equals $m/4$.
The required sum of residual side lengths there is
$(a+\rho)/(1+\rho)=m/a$. If $2p\ge m/a$ the cutoff does
not reduce this value. Otherwise the maximizing point lies
in the clipped piece, by strict concavity and the matching
first derivatives. In terms of $z=1-T$ the function there is
\[
        p(a+(1-a)z-p)-(2-m)z^2/4 .
\]
Its maximum equals
\[
             pa-p^2+\frac{p^2(1-a)^2}{2-m}
                         =pa-p^2a^2/m .
\]
These identities follow from $m-a^2=(a-m)^2$.
Dividing by $p(1-p)$ proves the formula in
Theorem~\ref{th:square}. For $p=1/2$ the inversion amounts to
solving $m(a)=v$ on $[0,1]$.

\paragraph{The low entropy edge.}
Take $p=\log 2/\log 6$ and $0<t<\log 2$. Let $K_t$ be the set of
points admitting a square limit of doubling entropy at most $t$,
as in \cite[Theorem~1.6]{Usuki}. Put $\theta=t/\log 2$. Then
\[
 \di K_t=1-F_p^{-1}(1-\theta)
   =(1-p)\theta+p(1-p)^2\theta^2+O(\theta^3)
                     \qquad(\theta\downarrow0).
\]
Indeed $K_t\subset\{A\ge1-\theta\}$. For the lower bound use
Theorem~\ref{th:trade} with $r=1$ and $s=1-F_p^{-1}(1-\theta)$.
A limit actually attains mass $1-\theta$ at zero there, and no
limit has greater singular mass. Thus the least entropy is attained
and equals $t$ on the lower set. This also gives packing dimension
one and locally infinite critical measure.

For direct evaluation set $c=1-p$. On the clipped branch
$m(1-s)>2p(1-s)$ near $\theta=0$ one has
\[
     s=c\theta+
       \frac{2pc^2\theta^2}
        {1+2c^2\theta+\sqrt{1+4c^2\theta(1-\theta)}} .
\]
Indeed $z=1-(1-s)^2/m(1-s)$ satisfies
$z(1+2s-2z)=s^2$ by the identity above, and $s=c\theta+pz$.
Solving the quadratic for the root continuous from $z=0$ gives
the formula and the expansion.

\section{Equality and the gap between the dimensions}\label{sec:equality}

\subsection{What an extremal joint law looks like}

Even at a fixed starting point, equality can determine a whole
sequence of intervals of description lengths. We give the result
for two coprime bases at the unrestricted upper rate. Use height
coordinates with short side $p$, and total height one.
Fix $0<a<1$ and put
\[
 m=m(a),\quad \rho=a-m,\quad c=2pa/m,\qquad
 t_0=0,\quad 1-t_i=\frac{\rho}{1+\rho}\min(1-t_{i-1},c).
\]
Let $h_i=a(t_i-t_{i-1})$ and $u_i=t_i-h_i$.
Place one simplex $\Delta_i$ of length $h_i$ at top $t_i$ using the optimal
residual sides of Section~\ref{sec:max}. Write $C_a$ for their
union intersected with the box. Figure~\ref{fig:profile} shows an example.

\begin{theorem}\label{th:equality}
Suppose $\ubar^A(x)\ge 1-a$ and along a sequence of normalized
heights $n\to\infty$ the joint box laws converge, with singular
mass $F_p(a)$ in the circle marginal. Almost everywhere on $C_a$
the conditional laws are singular, and almost everywhere off
$C_a$ in the box they are Haar. If the limit gives mass $F_p(a)$
to a specified periodic orbit $O$, its conditional law on $C_a$
is the uniform law of that orbit.

Along the same sequence, $K_{nt}^A(x)/n$ converges uniformly on
$[0,1]$ to the function starting at zero with slope one on
$[t_{i-1},u_i]$ and constant on $[u_i,t_i]$, for every $i\ge1$.
\end{theorem}

\begin{proof}
We give a sharp inequality for a single step with initial and final
remaining times $w>z\ge0$. Define
\[
 U(w)=
 \begin{cases}
    mw^2/4 & w\le c,\\
    mc^2/4+pa(w-c)&w\ge c .
 \end{cases}
\]
Then
\begin{equation}\label{eq:sharp}
 V(a(w-z),z)\le U(w)-U(z),
 \qquad\text{with equality precisely at }
          z=\frac{\rho}{1+\rho}\min(w,c).
\end{equation}
For $w\le c$ this is \eqref{eq:quad}. At equality there the
residual sides sum to $mw/a\le2p$. For $z\ge c$ the area is
strictly less than $pa(w-z)$ by the short-side strip bound.
For $z<c<w$ start at $c$ and use the slope bound $p$ in the
first argument of $V$. At the unique equality point for $c$
the sum of residual sides is $2p$ and $z<p$. The slope from
then on is exactly $p$. This proves \eqref{eq:sharp}.
Notice that $U(1)=p(1-p)F_p(a)$.

Along any further subsequence take a convergent deficit profile.
Use the admissible full cover and order it by increasing top,
breaking ties by any fixed enumeration. Assign to member $i$
an interval $[l_i,r_i]$ with
\[
       l_i=\frac1a\sum_{j\ \mathrm{before}\ i}h_j,\qquad
       r_i=l_i+h_i/a .
\]
For the moment $h_i,t_i$ denote the data of this cover.
By gluing and the lower rate, $r_i\le t_i$, also for infinitely
many predecessors. The intervals have disjoint interiors in
$[0,1]$. The actual area of each member in the box is at most
\[
       V(h_i,1-t_i)\le V(h_i,1-r_i)
                        \le U(1-l_i)-U(1-r_i),
\]
using zero for its actual area if the corner is outside.
Summing gives at most $U(1)$, also for countably many intervals
by integrating the derivative of $U$. Equality forces equality for
every member and coverage of $[0,1]$ up to length zero.

By \eqref{eq:sharp} each interval starting in a compact subinterval
of $[0,1)$ has length bounded below there. Hence there is a first
interval starting at zero and consecutive endpoints are forced
by the recursion in the statement. At each maximizing step,
$z=1-r_i$ satisfies $z<\min(h_i,p)$. The area is strictly
increasing in $z$ just to the left of this value, so $t_i=r_i$.
The optimal corner is unique as well. For the smaller residual
side $y$ and fixed sum $h_i+z$, the area increases strictly up to
the optimal $y$. It is $yh_i-y^2/2$ for $y\le z$ and
$y(h_i+z-y)-z^2/2$ thereafter. Thus the full cover is the one
in the statement. Finally \eqref{eq:conditional} forces unit
singular fraction almost everywhere on its intersection with
the box. In the orbit case use transitivity there.

At $t_i$ the sum of the first $i$ lengths is $at_i$.
The lower rate and gluing give $k(t_i)=(1-a)t_i$. The interval
$[u_i,t_i]$ is flat by Section~\ref{sec:upper}. The entire
remaining increment between successive $t_i$'s now requires
slope one on the gap. This determines every subsequential
profile, proving the uniform convergence.
\end{proof}

\begin{figure}[htbp]
\centering
\definecolor{orbitblue}{HTML}{087E80}
\definecolor{orbitdark}{HTML}{243F61}
\begin{tikzpicture}[font=\small, line join=round, line cap=round]
\begin{scope}[x=10cm,y=10cm]
  \node[color=orbitdark] at (.1934,.685) {\textbf{Exponent box}};
  \fill[orbitdark!4] (0,0) rectangle (.386853,.613147);
  \draw[orbitdark!45,densely dashed]
       (0,.414214)--(.386853,.027361)
       (.215280,.613147)--(.386853,.441574);
  \foreach \x/\y/\u/\v in {
     .093960/.320254/.215280/.441574,
     .336600/.562895/.357416/.583710,
     .378231/.604525/.381802/.608097}{
    \filldraw[fill=orbitblue!32,draw=orbitblue,line width=.5pt]
       (\x,\y)--(.386853,\y)--(.386853,\v)--(\u,.613147)--(\x,.613147)--cycle;
  }
  \draw[orbitdark,line width=.6pt] (0,0) rectangle (.386853,.613147);
  \node[below left] at (0,0) {$0$};
  \node[below] at (.386853,0) {$p$};
  \node[left] at (0,.613147) {$1-p$};
  \node[color=orbitdark] at (.195,.125) {Haar};
  \node[color=orbitdark] at (.214,.443) {singular};
  \fill[orbitblue] (.09396,.320254) circle (1.3pt);
  \node[anchor=north west,color=orbitdark] at (.094,.32) {\footnotesize $a_1$};
  \node[anchor=west,color=orbitdark] at (.425,.545) {$\Delta_2$};
  \draw[orbitdark,thin] (.425,.546)--(.355,.585);
\end{scope}
\begin{scope}[shift={(6.65cm,0cm)},x=8cm,y=10cm]
  \node[color=orbitdark] at (.50,.685) {\textbf{Information in the prefix}};
  \foreach \l/\r in {.414214/.828427,.899495/.970563,.982756/.994949}{
    \fill[orbitblue!12] (\l,0) rectangle (\r,.55);
  }
  \draw[orbitdark!40,dashed] (0,.5)--(1,.5)--(1,0);
  \draw[orbitdark!65,densely dashed] (0,0)--(1,.5);
  \draw[orbitdark,->] (0,0)--(1.065,0) node[below] {$t$};
  \draw[orbitdark,->] (0,0)--(0,.60) node[above] {$k(t)$};
  \node[below left] at (0,0) {$0$};
  \node[left] at (0,.5) {$1/2$};
  \node[below] at (1,0) {$1$};
  \draw[orbitdark,line width=1.15pt] (0,0)--(.414214,.414214)
   --(.828427,.414214)--(.899495,.485281)--(.970563,.485281)
   --(.982756,.497475)--(.994949,.497475)--(1,.5);
  \draw[orbitblue,line width=1.8pt]
   (.414214,.414214)--(.828427,.414214)
   (.899495,.485281)--(.970563,.485281)
   (.982756,.497475)--(.994949,.497475);
  \node[below] at (.414214,0) {$u_1$};
  \node[below] at (.828427,0) {$t_1$};
  \node[above,color=orbitblue!85!black] at (.621,.414214) {\footnotesize first stop};
  \node[below right,color=orbitdark] at (.58,.29) {$t/2$};
\end{scope}
\end{tikzpicture}
\caption{Equality for the square of exponents of $2$ and $3$ at
lower rate $1/2$. On the left $p=\log 2/\log 6$ and the shaded
regions are the first three simplices cut by the box. On the right
the corresponding height intervals are precisely the first three
stops. Their endpoints tend to one with ratio $3-2\sqrt2$ for
the remaining time.}\label{fig:profile}
\end{figure}

The existence of an actual extremal limit is part of the hypothesis.
Singular mass need not be preserved on passing to a further limit
of different limiting laws.

\subsection{The small gap asymptotic in every rank}

Fix $0<s<1$ and let $r\downarrow s$, so $a=1-s$ is fixed and
$b=1-s/r\downarrow0$. Put $q=1-b/a$. For every step of
\eqref{eq:box} the allowed length satisfies
\[
     h_i^d\le \frac{b^d}{1-q^d}\big(t_i^d-t_{i-1}^d\big).
\]
Indeed divide by $t_i^d$ and use the decrease of
$(1-x)^d/(1-x^d)$ on $[0,1)$ after the switch at $x=q$.
Together with \eqref{eq:volume} this gives the upper bound
$b^d/((1-q^d)d!P)$. Use the geometric endpoints
$1,q,q^2,\ldots$ backwards, taking finite truncations.
At each endpoint $t$ the allowed length is $bt$.
For all sufficiently small $b$, each $p_i\ge b$. Thus the
entire small simplex fits whenever $1-t\ge(d-1)bt$.
At most $O_d(1)$ of these geometric endpoints fail the latter
test, as follows by taking logarithms of $q^j>1/(1+(d-1)b)$.
They cost $O_p(b^d)$ altogether. Since $1-q^d\sim db/a$,
this proves the asymptotic stated after Theorem~\ref{th:trade}.

\subsection{Uniform polynomial phases}

For any nonzero integer $h$ and fixed $D\ge0$, one may also use
the statistic
\begin{equation}\label{eq:poly}
  \limsup_n\ \sup_{\deg P\le D}
    \left|\sum_u \omega_n(u)e^{2\pi i(h b^u x+P(u))}\right|,
\end{equation}
where $\omega_n$ are the normalized site weights of the window
and the real polynomial $P$ may vary freely with $n$.
Along any subsequence giving a circle limit $\mu$, the corresponding
limsup is at most $\sg(\mu)$. Thus the upper bounds for $A$ hold
for these tests as well. In the simultaneous lower constructions
use $O=\{0\}$ and $P=0$ to attain them. In particular
Theorem~\ref{th:square} holds also for \eqref{eq:poly} with uniform
weights on the square, and Theorem~\ref{th:exact} gives cancellation
for every such test at the indicated points.

Here is the short argument, which also explains the uniformity
in $P$. Averaging each summand over its translates $u+je_1$,
$0\le j<R$, costs $o(1)$ for fixed $R$, since each fixed shift
of $\omega_n$ has vanishing $\ell^1$ difference by Riemann
approximation. Write $e(t)=\exp(2\pi i t)$ and $c=b_1$.
All strings $e(P(u+je_1))$ are within $\eps$ in supremum norm
of a common list of $M=O_{D,\eps}((1+R)^{D(D+1)/2})$ strings
of unit moduli, by rounding the coefficient of $j^l$ modulo
one at resolution proportional to $\eps R^{-l}$.
Hence it suffices to integrate against $\mu$ the maximum over
this list of
\[
              \left|R^{-1}\sum_{j<R}v_j e(h c^j y)\right|.
\]
The singular part contributes at most its mass. Under $\haar$
we can first remove the largest power of $c$ dividing $h$ by
a change of variable. The conditional mean of $e(hc^j y)$
given $c^{j+1}y\bmod1$ is then zero by averaging the $c$ inverse
branches. For either sign of the real or imaginary part of one
summand, the conditional exponential moment at $t>0$ is at most
$\cosh t\le e^{t^2/2}$, by convexity on $[-1,1]$.
Successive conditioning from $j=0$ bounds each exponential
moment of a real sum by $e^{Rt^2/2}$. The expected maximum of
the $4M$ real sums is at most $\ln(4M)/t+Rt/2$.
Optimizing and converting to complex moduli bounds the Haar
contribution by $2\sqrt{\ln(4M)/R}$. Take $R\to\infty$ and
then $\eps\downarrow0$.
\medskip
\phantomsection\addcontentsline{toc}{section}{References}
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/046a300015f81fab80bb1286d989c0f4fc5ae1d5/box-profiles}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/046a300015f81fab80bb1286d989c0f4fc5ae1d5/box-profiles/Routes.lean}{Formal statements}}\par

\end{document}